\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{fancyvrb}
\usepackage{upquote}
\usepackage[bottom]{footmisc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact ranks and spectral laws for splitting and restriction on invariant polynomial spaces},pdfauthor={Zi-Yang Lin and Yang-Guang Yang},pdfsubject={Spectral theory and invariant tensors}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\inv}{\operatorname{Inv}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\fin}{\qed}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\boxx}[1]{\par\smallskip #1\par}
\newcommand{\ind}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathcal E}
\newcommand{\CC}{\mathcal C}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem*{refinement}{Proposition}
\newtheorem*{corollary}{Corollary}
\begin{document}
\begin{center}
{\LARGE\bfseries Exact ranks and spectral laws for splitting and\\[3pt] restriction on invariant polynomial spaces\par}
\vspace{12pt}
{\large Zi-Yang Lin\textsuperscript{1,2}\qquad
\href{https://orcid.org/0000-0001-9236-7544}{Yang-Guang Yang}\textsuperscript{*}\par}
\vspace{6pt}
{\small
\textsuperscript{1}State Key Laboratory of Heavy Ion Science and Technology,\\
Institute of Modern Physics, Chinese Academy of Sciences, Lanzhou, Gansu, 730000, China\\[2pt]
\textsuperscript{2}School of Nuclear Science and Technology, University of Chinese Academy of Sciences,\\
Beijing, 100049, China\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\footnotetext[1]{Corresponding author. \href{mailto:yangyangguang1991@gmail.com}{\texttt{yangyangguang1991@gmail.com}}}
\endgroup
\begin{abstract}
We study splitting and restriction maps on invariant polynomial spaces indexed by positive integer compositions. A split takes a weighted mean, inserts a Lie bracket and multiplies by a relative coordinate and a truncated exponential. We determine the rank for two, three and four input slots at every total index, degree budget and circle weight. Five labelled packets suffice for three slots above total index four; a four-packet certificate already closes the symmetric trilinear branch, while the alternating branch has a row-count obstruction in the independent-evaluation architecture. In four slots we find an exterior-square relation at index five and a symmetric two-parent relation at index six. For all indices from seven onwards, a polynomial change of columns permits a single finite-field calculation across residue classes. Overlapping seven-packet restrictions and a five-packet induction then prove injectivity on eligible degrees. In arbitrary order we prove injectivity at the first eligible budget and give a uniform degree test, a rational Hilbert series algorithm and fixed-index defect bounds from the support of a cokernel. We prove spectral laws for two indefinite restrictions and isolate a logarithmic contribution from nearly coincident planes. For the normalized singular values of splitting, the Wasserstein distance $W_p$ to the limiting law has order $B^{-1}+(\log K)^{-1}$ for every fixed $1\le p<\infty$. Here $B$ is the degree budget and $K$ the total index. We also identify the first logarithmic correction to smooth linear statistics.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 15A18. Secondary 15A03, 15A72.}
\section{Introduction}
Restriction to a single diagonal identifies two polynomial variables. Summing the adjoints of several such restrictions can create relations that no single summand detects. For instance, in the family studied here, at total index $K=4$, budget $B=6$ and weight $J=0$, there are 18 eligible input directions of order three and the image has dimension 17. We identify the lost direction as the first term of a graded exterior square. Increasing $K$ by one removes this obstruction at every degree.

There are two different questions. At finite degree we ask for the exact dimension of the image. In the joint limit of $K$ and $B$ we ask how the nonzero spectrum is distributed. A limiting law alone can miss an entire family of exact relations. For the restriction operators even the choice of denominator matters, since averaging over the whole source yields a point mass at zero after normalization.

\begin{samepage}
\paragraph{Results.}
Write $d_n(K,B,J)$ for the dimension defined below. For fixed $n\ge2$ and $J$ the three asymptotic counting and size scales are
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Operator & Counting scale & Size scale & Limit\\\midrule
Constant compression $\CC_n$ & $K^{n-2} B^{2n-3}$ & $B$ & (5)\\
Full restriction $\EE_n$ & $K^{n-1} B^{2n-3}$ & $BK$ & (4)\\
Splitting $A_n$ & $K^{n-1} B^{2n-1}$ & $B\sqrt{\log K}$ & (10)\\
\bottomrule\end{tabular}
\end{center}
\end{samepage}
Theorems 1 and 2 establish these limits. Theorems 3--6 imply, for integral budgets and weights,
\[
\begin{aligned}
\rank A_2 &=d_2(K,B-2,J) &&(K\ge3),\\
\rank A_3 &=d_3(K,B-2,J)-\ind_{K=4} b(B,J) &&(K\ge4),
\end{aligned}
\]
where $b$ counts the exterior relations in Section~\ref{sec:defect}. Theorem 5 bounds the necessary test degree by $n(n-1)$ for any $n$. Theorem 6 instead removes the dependence of the matrix sizes on $K$ in the three-slot problem. Theorem 7 separates two scales in a block tridiagonal sum.

Theorem 8 gives the exact four-slot analogue of the exterior-square formula at $K=5$. At fixed $J$ the defect has leading term $B^5/80$. In Theorem 9 we determine the leading term at $K=n+1$ in any order $n\ge3$ and prove an improved upper bound for $K\ge n+2$. Theorem 10 reduces the uniform problem to tuples containing two unit indices and saves two powers of $K$ in (12). The fixed-index budget exponent is attained at $K=n+2$ for $n\ge4$. Theorem 11 identifies the symmetric-square defect at $K=6$ and proves four-slot injectivity on eligible degrees for every $K\ge7$. Its certificates use the same prime for all totals, including those at which a block weight vanishes modulo that prime. On the spectral side Proposition 1 quantifies the loss in replacing all restrictions by a single marked pair. Proposition 2 gives the limits at both ends of the two-slot spectra. Proposition 3 supplies a finite lower bound for the positive singular values. Theorem 12 gives a first trace correction and the sharp two-parameter rate in (10), even when the two errors have comparable size.

\paragraph{Relation to other methods.}
Generalized locally Toeplitz sequences describe spectral symbols for variable-coefficient matrices and their tensor products \cite{glt,tensor}. Singular Berezin--Toeplitz operators give a related example of a spectral law for data supported on a submanifold \cite{uribe}. A recent theorem of Ramirez-Monta\~no \cite{ramirez} treats singular symbols on a fixed isotropic or co-isotropic submanifold in the weighted Bergman ball. Le Floch \cite[Theorems~4.4 and~5.9]{lefloch} gives principal-angle
coefficients in crossing traces for transverse Lagrangian submanifolds and
an explicit angle-dependent fidelity bound for great circles. Huang, Wang
and Zeng \cite{huang} describe singular-value decay for compact Toeplitz
and Hankel operators on Fock-type spaces. Our limits concern empirical
measures of finite restrictions and splittings with two growing cutoffs.
The comparison
here combines a sharp Hermite cutoff, fixed circle weight, the transition
at $(1-\rho^2)B^2$ of order one, composition-dependent angles and projection
to invariant tensors. A two-variable Mehler identity yields two-sided
bounds and the harmonic composition average in Proposition~1. Weighted power sums, their finite-module criterion and arrangements of repeated coordinates are established subjects \cite{bc,er}; the local formal-neighbourhood method also appears in \cite[Section~3]{bc}. Mixed moments are multisymmetric functions after repeating each slot according to its integral index; their classical invariant-theoretic presentation is discussed in \cite{vaccarino}. Earlier low-order $\mathrm{SU}(3)$ invariant tensors and relations among them were studied by Dittner \cite{dittner,dittner2}. The internal tensors used here are not themselves a novelty claim. A recent unreviewed preprint of Graham \cite{graham} studies freeness and relations for $q,t$-deformed Newton sums. That parameter problem differs from the split-adjoint cokernel considered here, and no result of that preprint is used in our proofs. Here first normal derivatives make the split adjoint linear over moments. We use regular sequences in the ambient polynomial rings, then control the generator degrees of a kernel by a first Koszul homology computation. Our finite certificates use integer elimination and forward differences. Interactive verification of linear algebra is developed in \cite{dk}. Here all rank lower bounds can be replayed deterministically, with full elimination where required. The proofs of the finite rank results can be read independently of the spectral estimates by starting with the space and the definition of $A_n$.
\section{Space, normalization and the pair operator}
Let $V=\mathfrak{sl}_3(\mathbb C)$ with the adjoint action of $\mathrm{SU}(3)$ and an orthonormal basis of Hermitian generators for $2\tr(X^*Y)$. Write $[T^a,T^b]=\mathrm i\sum_c f^{abc}T^c$ and $d^{abc}=2\tr(\{T^a,T^b\}T^c)$. A slot carries a copy of $V$, an integer index $k\ge1$, a sign $h=\pm1$ and exponents $p,q\ge0$. Write $e=\sum(p+q)$. In the ordered tensor product take $\sum k=K$, $e\le B-n$, $\sum(h+p-q)=J$, then impose simultaneous permutation invariance and the diagonal group action by taking the joint fixed space. Call this space $\HH_n(K,B,J)$ and its dimension $d_n(K,B,J)$. Use the tensor product inner product with orthonormal ordered labels. Throughout the limit theorems $n\ge2$ and $J$ are fixed and $K,B\to\infty$ independently. Indices, budgets and weights are integral. Use $d_n=0$ for infeasible budgets. Ranks of splitting maps count input dimensions. All empirical measures specify their denominator, in particular whether zero entries are retained.
\subsection{A normalized restriction}
For each ordered index tuple realize the exponent basis by planar Hermite functions in variables $X_i\in\mathbb R^2$. More precisely, for $X=(u,v)$ apply the commuting operators $((u-\partial_u)\pm\mathrm i(v-\partial_v))/2$ to the Gaussian, with powers $p,q$ and divisor $\sqrt{p!q!}$. They give weights $p-q$ and transform naturally under orthogonal changes of slot coordinates. Use measure $\dd^2X_i/\pi$ and degree-zero function $\exp(-|X_i|^2/2)$. Rotate the pair to its weighted centre and relative coordinates. The unit normal in slot indices is
\[
 d_{ab}=(\sqrt{k_b}\,e_a-\sqrt{k_a}\,e_b)/\sqrt{k_a+k_b}.
\]
$R_{ab}$ sets the relative coordinate to zero, keeping all tangential Hermite modes and internal labels. This is evaluation in normalized coordinates. The relative Hermite basis elements vanish there unless $p=q$ by rotation covariance. For $p=q=l$ the value is $(-1)^l$, as follows by taking the coefficient of $a^l b^l$ in the exponential generating function $\exp(-ab)$ at the origin. Thus, for remaining degree $e'$,
\[
 R_{ab}R_{ab}^*=D,\qquad D(e')=1+\lfloor (B-n-e')/2\rfloor. \tag{1}
\]
Stack all unordered pairs into $R$ with the pair label retained. Use the invariant subspace of the target, identified isometrically with the marked pair $12$ invariant under its stabilizer by multiplying that component by $\sqrt{\binom n2}$. Equivariance allows either projection order.

\subsection{Internal matrix}
Write $s=k_a+k_b$, $1\le i,j<s$, $b_i=2i/s-1$, $U_{ij}=1$, and set $T_{ii}=0$ and $T_{ij}=(i+j)(2s-i-j)/(i-j)^2$ for $i\ne j$. In $V^{\otimes2}$ use the decomposition $8\otimes8=(1\oplus8_s\oplus27)\oplus(8_a\oplus10\oplus\overline{10})$ from the Littlewood--Richardson rule \cite{fh}. Retain $1,8_s,27,8_a$ with $(c,\epsilon)=(3,+),(3/2,+),(-1,+),(3/2,-)$ respectively. Here $\epsilon$ is exchange parity. Both ten-dimensional summands have $c=0$. The index $i$ ranges over the decompositions $(i,s-i)$ of the fixed sum $s$. The pair centre and every passive label are identified across these decompositions. Put $G=-2cL/s$ as follows.
\begin{center}\small
\begin{tabular}{@{}cccl@{}}\toprule
Sign sum & $\epsilon$ & $L$ & Split space\\\midrule
$\pm2$ & $+$ & $T+U$ & even under $i\mapsto s-i$\\
$\pm2$ & $-$ & $T$ & odd under $i\mapsto s-i$\\
$0$ & $+$ & $T-U$ & all, positive sign first\\
$0$ & $-$ & $T-3U-2bb^t$ & all, positive sign first\\\bottomrule
\end{tabular}
\end{center}
The mixed-sign embedding is $x\mapsto(x,\epsilon\,\mathrm{rev}(x))/\sqrt2$. Define $\EE_n=\tfrac12 R^*GR$ and $\CC_n$ by setting $T=bb^t=0$ in the table. The factor $1/2$ per unordered pair gives $n(n-1)/4$ on a single marked pair. The operators are defined on the finite-dimensional invariant source. Moving between the Hermite and polynomial realizations always identifies orthonormal basis elements with the same exponents.

\section{The nonzero spectral laws}
Let $m_R=[V^{\otimes(n-2)}:R]$, $a_n=\dim\inv(V^{\otimes n})$, $u_n=m_1+2m_8+m_{27}$, $v_n=3(m_1+m_8+m_{27})+m_8$, and $\beta_j=[2^{2j-1}(2j-1)((j-1)!)^2]^{-1}$. Let $M_E$ count all target coordinates in the pair table, including possible accidental kernel vectors. Let $M_C$ count just one normalized constant split per nonzero channel of $\CC_n$. Retain tangential modes in both. These target dimensions are counted after
the joint symmetry projection: equivalently, the marked-pair target carries
its stabilizer invariance, and is not multiplied by $\binom n2$ again.
\[
\begin{aligned}
d_n&\sim \frac{2^n a_n\beta_n}{n!(n-1)!}K^{n-1}B^{2n-1},\\
M_E&\sim\frac{2^{n-1}u_n\beta_{n-1}}{(n-2)!(n-1)!}K^{n-1}B^{2n-3},\\
M_C&\sim\frac{2^{n-2}v_n\beta_{n-1}}{((n-2)!)^2}K^{n-2}B^{2n-3}.
\end{aligned}\tag{2}
\]
\begin{theorem}\label{result:theorem-1}
Fix $n\ge2$ and $J\in\mathbb Z$, and let $K,B\to\infty$ independently. Write $W_2$ for quadratic Wasserstein distance and count eigenvalues with multiplicities. For $F=E,C$, $\rank H_F/M_F\to1$, where $H_E=\EE_n$, $H_C=\CC_n$. Integrals of continuous functions on a common compact interval converge for the empirical measure on the nonzero eigenvalues at the stated scale. Take independent $Y,X,V_0,\Theta$ with
\[
 \Pr(Y\le y)=y^{2n-3},\quad X\sim{\rm Beta}(2,n-2)\ \ (n>2),\quad
 V_0\sim{\rm Unif}[0,1],\quad\Theta\sim{\rm Unif}[0,2\pi]. \tag{3}
\]
The distribution functions are specified on $[0,1]$. For $n=2$ put $X=1$. Independently draw the full representation channel with weights $(m_1,m_8,m_{27},m_8)/u_n$ in the order $1,8_s,27,8_a$. Then
\[
 \frac{\lambda_E}{BK}\ \Longrightarrow\
 -\frac{c}{2}X(1-Y)\,4V_0(1-V_0)
 \left[\tfrac12(\Theta-\pi)^2-\tfrac{\pi^2}{6}\right].\tag{4}
\]
For the constant compression, form a multiset containing $(-c,-c,c)$ for each symmetric copy and $3c$ for each copy of $8_a$. Draw $Z$ uniformly from its $v_n$ elements, independently of $Y$. Then
\[
 \lambda_C/B\ \Longrightarrow\ Z(1-Y)/2. \tag{5}
\]
\end{theorem}

\textit{Proof of the counting formulas.} With $j$ planes at fixed circle weight $m$, the count is the sum of $\binom{p+j-1}{j-1}\binom{q+j-1}{j-1}$ over $p-q=m$, $p+q\le B-O(1)$. Summing leading powers gives $\beta_jB^{2j-1}$. Thus $e'/B$ has law (3) in the limit. The ordered index count is $\binom{K-1}{n-1}$. Distinct passive slot indices allow division by $(n-2)!$ on the target and distinct inputs by $n!$ on the source. Repeated indices cost a relative $O(1/K)$ whenever possible. For the full operator each retained copy contributes $2(s-1)+O(1)$ splits across signs. The constant compression counts merged compositions only. These facts give (2) and the sum-of-two-parts law for $s/K$ in (4).

\section{Two crossing planes at a sharp cutoff}
For two distinct pair normals, rotate their span to two planes, leaving $n-2$ other planes unchanged. Put $\rho=d_{ab}\cdot d_{cd}$ up to sign. In the span let $K_L$ be the kernel obtained by evaluating the two ends of the degree-$\le L$ projector on the two respective tangential planes, without a weight restriction.
\subsection{A bivariate identity}
For real $|t|,|u|<1$ and then by power series continuation,
\[
 \sum_{L,M\ge0}t^Lu^M\langle K_L,K_M\rangle_{\HS}
 =\frac{1}{(1-t)(1-u)(1-tu)^2\big[(1+tu)^2-\rho^2(t+u)^2\big]}. \tag{6}
\]
Indeed the generating kernel in $t$, at planar coordinates $x,y$, is the Mehler kernel
\[
 \frac{\exp[-\tfrac{1+t^2}{2(1-t^2)}(|x|^2+|y|^2)
                  +\tfrac{2t\rho}{1-t^2}x\cdot y]}{(1-t)(1-t^2)^2}.
\]
For the product of two such kernels the Gaussian precision in each real coordinate pair has equal diagonal parameters $(1-t^2u^2)/[(1-t^2)(1-u^2)]$ and off-diagonal $-\rho(t+u)(1-tu)/[(1-t^2)(1-u^2)]$, using exponent $-x^t Qx$. The integral over both copies gives $1/\det Q$ in the chosen measure. Cancellation gives (6).

Set $t=r e^{i\theta}$, $u=\bar t$, $r=\exp[-1/(B+1)]$ and integrate in $\theta$ with normalized measure. The last bracket is at least $(1-r^2)^2+4r^2(1-\rho^2)$ and the mean of $|1-t|^{-2}$ is $(1-r^2)^{-1}$. Since $r^{2L}\ge e^{-2}$ for $L\le B$,
\[
 \sum_{L\le B}\|K_L\|_{\HS}^2
 \lesssim (1+B)^3 \min\{(1+B)^2,(1-\rho^2)^{-1}\}. \tag{7}
\]
\subsection{Restoring circle weight}
At degree $e$ of the common $n-2$ planes each prescribed circle weight has multiplicity $O_n((1+B)^{2n-6})$ for $n\ge3$. For each such weight the complementary circle weight is determined. Summing over the latter is bounded by the full squared Hilbert--Schmidt norm of $K_{B-n-e}$, since the kernel preserves the planar rotation. Sum over $e$ only once, using (7). At fixed index labels and signs the squared crossing norm is at most
\[
 C_n (1+B)^{2n-3}\min\{(1+B)^2,(1-\rho^2)^{-1}\}.
\]
For $n=2$ there are no crossing terms. The common modes are unchanged, so the crossing has a direct sum decomposition over their orthonormal basis. In particular one sums the squared norms of the complementary weight blocks, with no extra factor for the number of weights. The estimate is for a sum over residual budgets.

\section{From one marked pair to the full spectrum}
Let $P$ be the orthogonal projection onto the active target coordinates, projecting also to the constant vector in the split coordinate when treating $\CC_n$. Write $S=PRR^*P$ on this target and continue to use $D$ for its diagonal part from (1), i.e. only the same-pair terms before taking invariants. Both the same-pair and off-pair sums commute with the symmetry projections.
\subsection{Summing the crossing estimate}
For disjoint pairs $\rho=0$. For pairs $ab,ac$ with indices $a,b,c$ (now denoting their numerical values),
\[
 (1-\rho^2)^{-1}=\frac{(a+b)(a+c)}{a(a+b+c)}\le\frac{a+b}{a}.
\]
In the full sum the average of $\min\{(1+B)^2,K/a\}$ is $O_n(\log(2+B))$, by splitting the harmonic sum at $K/(1+B)^2$. For the constant compression, drop the right projection using contractivity in Hilbert--Schmidt norm. The left constant-split compression contributes $1/(s-1)$ in squared norm, because different original composition labels are orthogonal in the domain before the right projection. A bounded sign or representation multiplicity costs only a constant. For shared slots sum at fixed $s=a+b$ and use the same harmonic estimate with $K$ replaced by $s$. For disjoint pairs the factor cancels the number of splits. Restriction to the invariant subspace can only decrease the norm. Explicitly, with $A=(1+B)^2$, the bound $N^{-1}\sum_{a=1}^N\min(A,N/a)\le 2+\log A$ applies to both averages. For the first, each $a$ occurs in $O_n(K^{n-2})$ ordered compositions. For the second we apply the estimate within each merged composition. Consequently, with $M=M_F$,
\[
 M^{-1}\|(S-D)/B\|_{\HS}^2=O_n(B^{-2}\log(2+B)).\tag{8}
\]
\subsection{Sharpness after invariant projection}
The preceding estimate can be improved for the constant compression. We also determine exactly when a logarithm occurs in the comparison of the Gram operators. This question concerns (8), prior to multiplying by the indefinite factor.

\begin{proposition}\label{result:proposition-1}
For fixed $n\ge3,J$, set $\mathcal L=1+\log\min\{K,B^2\}$. As both parameters grow independently,
\[
 \frac{\|(S-D)/B\|_{\HS}^2}{M_F}
 \asymp_{n,J}\frac{\mathcal L}{B^2}
 \begin{cases}1,& F=E,\\ K^{-1},&F=C.\end{cases} \tag{8a}
\]
In particular the upper bound in (9) becomes $O_{n,J}(\sqrt{\mathcal L}/(B\sqrt K))$ for $C$. No matching lower bound for the spectral distance is asserted.
\end{proposition}

\par\noindent\textit{Proof.}
We first show that the bound in (7) is two-sided, uniformly in $0\le |\rho|\le1$. Write $a_L=\|K_L\|_{\HS}^2$, $\delta=1-\rho^2$, and $g(T)=T^3\min(T^2,\delta^{-1})$, with $1/0=+\infty$. In the diagonal integral of (6), take $r=e^{-1/T}$ and $|\theta|\le1/T$, $T\ge2$. The first two factors in the denominator are together $O(T^{-4})$, and the last bracket is $O(T^{-2}+\delta)$. The integrand is positive. Hence $\sum a_L e^{-2L/T}\gtrsim g(T)$. The contribution of $L\ge AT$ is at most
$C g(T)\sum_{j\ge A} e^{-2j}(j+2)^5$
for integer $A$, by (7). Choosing $A$ large and fixed, then $T=N/A$, yields $\sum_{L\le N}a_L\asymp g(N)$.

Let $a_{L,m}$ denote the part of $a_L$ at circle weight $m$. It is zero for $|m|>L$, and $a_{L,m}=a_{L-1,m}$ when $L-m$ is odd. This follows because degree and weight have the same parity and the restriction preserves weight. Thus for either prescribed parity of $L-m$, the sum up to $L\le B/4$ is bounded below by a constant times $g(B)$, by pairing each allowed even step with its next odd step using only pairs with first member at most $\lfloor B/4\rfloor-1$. Indeed the partial sum to this smaller cutoff is still comparable to $g(B)$, and each odd step repeats its predecessor for the relevant $m$. At remaining common degree $e=B-n-L$ the required weight is $J-\sum h_i-m$. The parity condition is precisely $L-m\equiv B-J\pmod2$. For $L\le B/4$ both common exponents are bounded below by a positive multiple of $B$. Their multiplicity is $\asymp_{n,J} B^{2n-6}$ including when $n=3$. This proves the two-sided crossing estimate for each fixed tuple and sign choice,
\[
 \|R_{ab}R_{cd}^*\|_{\HS}^2\asymp_{n,J}
 B^{2n-3}\min(B^2,\delta^{-1}),
 \tag{8b}
\]
before projecting the internal indices or identifying permuted copies.

For $E$, the harmonic sum in (8) can also be capped by $O(1+\log K)$. For $C$, retain both constant projections. For fixed ordered pairs, the two merged lists determine the original tuple. In the shared case they display $(a+b,c)$ and $(a+c,b)$, in the disjoint case $(a+b,c,d)$ and $(c+d,a,b)$, with the remaining entries unchanged. Thus no coherent sum over splits occurs in any ordered matrix block, and the squared norm gains $1/((s-1)(s'-1))$ for the two pair sums $s,s'$. All finite sums over pair choices cost at most a constant.

For shared pairs put $t=a+b+c$. Their weighted angular factor satisfies
\[
 \frac{\min(B^2,(a+b)(a+c)/(at))}{(a+b-1)(a+c-1)}
 \le 4\min\left(\frac{B^2}{(a+b)(a+c)},\frac1{at}\right).
\]
For fixed $a,t$, summing the first term over $b$ costs
$O(B^2(1+\log(t/a))/t)$ by partial fractions. Sum it for $a\le t/B^2$ to obtain $O(1+\log B)$, or zero if $t<B^2$. Summing the second term for larger $a$ gives $O(1+\log\min(t,B^2))$. The total is $O(\mathcal L)$ for fixed $t$. There are $O_n(K^{n-3})$ choices of $t$ and the other indices together. For disjoint pairs, summing over the two splits cancels both denominators, leaving $O_n(K^{n-3})$ choices. This proves the claimed upper bounds upon using (2).

For the lower bounds, take all signs positive and a unit fully symmetric invariant tensor of order $n$. Such a tensor exists, by polarizing a product of the nonzero quadratic and cubic trace polynomials, since $n=2u+3v$ with $u,v\ge0$. All symmetric pair rows are active. Use triples $a,b,c$ with $1\le a\le\varepsilon K$ and the other $n-1$ indices, including $b,c$, in disjoint short intervals inside $(0,K)$ on the scale $K$, all comparable to $K$. Choose interval centres with sum one after scaling, and take $\varepsilon$ small compared to their widths and separations. For each $a$ there are $\gtrsim_n K^{n-2}$ choices after enforcing the total. All original labels are distinct.

For $E$, an invariant target block is indexed by the unordered marked pair and the remaining unordered labels. The blocks marked $\{a,b\}$ and $\{a,c\}$ identify a single crossing up to simultaneous permutation. Indeed one may transport both to the unique list sorted by its distinct indices. The orbit normalizations cancel the common number of ordered copies. For $C$ the two target blocks have passive multisets $\{c\}\cup R$ and $\{b\}\cup R$, with $R$ the remaining $n-3$ labels. Their intersection has size $n-3$. Disjoint marked pairs would require two passive labels on each side to sum to the opposite marked sum, with the other $n-4$ passive labels equal. This would force $b+r=a+b$ and $c+r=a+c$ for some $r\in R$, impossible since $r\ne a$. The shared crossing is unique up to ordering. Each ordering transports the same operator on the freely chosen tangential coefficient space, since simultaneous permutations intertwine the restrictions and our internal tensor is symmetric. The ordering factors are positive and bounded above and below in terms of $n$. In particular projection cannot cancel this block. Distinct choices give distinct block pairs up to bounded multiplicity.

Here $\delta^{-1}\asymp K/a$, and for $C$ the two normalizations contribute $\asymp K^{-2}$ to the squared norm. Summing (8b) over these blocks gives (8a) since
$\sum_{a\le\varepsilon K}\min(B^2,K/a)\asymp K\mathcal L$.
The proof of (9) below gives the stated distance estimate.\fin

\subsection{Indefinite local factors}
The nonzero spectrum on the source equals that of $\frac12 S^{1/2}G S^{1/2}$ by polar decomposition, ignoring zero padding. Put $U=S/B$, $V=D/B$, $Q=G/K$ or $G$ for $\EE_n$ or $\CC_n$, respectively. The absolute row sums of $T$ are $O(s^2)$, so all three normalized matrices have bounded norm, using $\|R\|^2\le\binom n2\|D\|$. Also $[V,Q]=0$.
For $Z=\sqrt U-\sqrt V$, the Sylvester identity is
$\sqrt U Z+Z\sqrt V=U-V$. In left and right eigenbases its multipliers give
\[
 \|Z\sqrt V\|_{\HS},\ \|\sqrt U Z\|_{\HS}
 \le\|U-V\|_{\HS}.
\]
Self-adjointness gives $\|Z\sqrt U\|_{\HS}=\|\sqrt UZ\|_{\HS}$, and hence
\[
 \|Z^2\|_{\HS}
 \le\|Z\sqrt U\|_{\HS}+\|Z\sqrt V\|_{\HS}
 \le2\|U-V\|_{\HS}.
\]
Expand the sandwich around $\sqrt V$. Commutation with $\sqrt V$ bounds
the two linear terms, while Schatten H\"older gives
$\|ZQZ\|_{\HS}\le\|Q\|\|Z\|_4^2$. Therefore
\[
 \|\sqrt UQ\sqrt U-\sqrt VQ\sqrt V\|_{\HS}
 \le4\|Q\|\|U-V\|_{\HS}.
\]
Hoffman--Wielandt~\cite{hw} gives
\[
 W_2(\mu_{\rm padded},\mu_{\rm marked})\lesssim_n \sqrt{\log(2+B)}/B .\tag{9}
\]
Here each empirical law has $M$ atoms and the reference is $\tfrac12 VQ$. This bound precedes the limit in $K$. It need not control the most extreme eigenvalue.

\section{The local symbol and the splitting map}
\subsection{Proof of the limiting laws}
The variable-coefficient Toeplitz step below is an application of the classical
locally Toeplitz principle of Tilli~\cite{tilli}; the GLT framework and its
tensor-product extension are treated in~\cite{glt,tensor}. We give the short
moment proof to fix the normalization and the reflection branches. The
composition-dependent crossing estimate and the normalization by the active
target dimension are the additional ingredients needed here.
On the split space let $C_{ij}=1/(i-j)^2$ off the diagonal with zero diagonal and $D_s=\diag(i(s-i))$. Direct expansion gives $T=2(D_s C+C D_s)+U-I$. Truncating $C$ to bandwidth $l$ costs $O(1/l)$ in norm, uniformly in $s$. For fixed bandwidth and moment order $p$, a diagonal entry of the $p$th power of $T/s^2$ away from the ends is a sum over closed paths. Replacing $D_s/s^2$ along each path by its starting value costs $O_{l,p}(1/s)$, after dropping $(U-I)/s^2$ of norm $O(1/s)$. Averaging the starts gives the moments of $4V_0(1-V_0)\sum_{0<|j|\le l}e^{ij\Theta}/j^2$. The trace with a reflection inserted has only $O(pl+1)$ contributing starting points for the band part. Each reflection branch therefore has the same limiting law. Finally let $l\to\infty$ and use the Fourier series of a quadratic on $[0,2\pi]$.

The remaining rank-one terms have norm $O(s)$ before division by $s^2$. Small $s/K$ carries vanishing limiting weight as its threshold tends to zero. For the constant compression, the normalized constant vector contributes $s-1$ and $(s-1)/s\to1$ in probability. Substitution into (9) proves (4)--(5) for the padded lists. Neither law has an atom at zero. The fraction of zeros in each list tends to zero by the closed-set bound for weak convergence. This proves Theorem 1.\fin
\subsection{Extreme eigenvalues in order two}
\begin{proposition}\label{result:proposition-2}
For $n=2$ at fixed $J$ the minimum and maximum of $\EE_2/(BK)$ converge respectively to $-\pi^2/2$ and $\pi^2/4$. For $\CC_2/B$ they converge to $-3/2$ and $3/2$.
\end{proposition}

\textit{Proof.}
There are no crossings. In the full case let $s=K$, $A=D_s/s^2$. The matrix $T/s^2$ differs by $O(1/s)$ in norm from $4\sqrt A C\sqrt A$. Indeed off the diagonal the correction from $2(AC+CA)$ is $2(\sqrt{A_{ii}}-\sqrt{A_{jj}})^2/(i-j)^2$. A direct row sum gives $O(\log(2s)/s)$, which already suffices. To see the stronger bound use
\[
 |\sqrt{A_{ii}}-\sqrt{A_{jj}}|\le
 s^{-1/2}\left(|\sqrt i-\sqrt j|+|\sqrt{s-i}-\sqrt{s-j}|\right).
\]
The absolute correction is bounded by $4/s$ times the sum of the matrices $1/(i+j)$ and $1/(2s-i-j)$. Both have bounded norm by the Schur test with weights $i^{-1/2}$ and their reflection, using comparison with an integral. The remaining terms including $U-I$ cost $O(1/s)$. Fourier integration of the quadratic form of $C$ puts it between $-\pi^2 I/6$ and $\pi^2 I/3$. Since $4A\le I$, these bounds persist up to $o(1)$ after compression, including the reflection subspaces. Multiply by $-3D/B$ with $D/B\le1/2+O(B^{-1})$. Both endpoints occur in the support of (4), proving the limits. For the constant case the exact factors are $\pm3(K-1)D/(KB)$, and both signs occur with bounded tangential degree at fixed $J$. In particular the least nonzero absolute eigenvalue of the unscaled $\CC_2$ is exactly $3(K-1)/K$ whenever $K\ge2$ and at least one channel is feasible, since the last admissible tangential degree in that channel has $D=1$.\fin

\subsection{Definition of the splitting operator}
In polynomial coordinates use the orthonormal monomials $x^p y^q/\sqrt{p!q!}$. Real orthogonal slot rotations act separately on $x,y$. For a split $s=i+j$ retain the parent as the pair centre, substituting $(\sqrt i\,x_i^\pm+\sqrt j\,x_j^\pm)/\sqrt{s}$ for the corresponding parent variables. Set $r_\pm=(\sqrt j\,x_i^\pm-\sqrt i\,x_j^\pm)/\sqrt{s}$, where $x^+=x,x^-=y$ and subscripts now denote the two output slots. For parent sign $t$, output signs $h,g$ and $\mu=t-h-g=\pm1$ put
\[
 w=-\ind_{t=g}\sqrt{j/(is)}+\ind_{h=-g}\sqrt{ij/s}/s-\ind_{t=h}\sqrt{i/(js)}.
\]
For other $\mu$ put the component equal to zero. The ordered split $W_{ab}$ multiplies by $f^{pab} w\,r_\mu\exp(-r_+r_-)$, truncates to the output budget, and sums over admissible labels. In $f^{pab}$ the letters $p,a,b$ are basis indices in $V$, distinct from the slot positions in $W_{ab}$ and $\sum_{ab}f^{pab}f^{qab}=3\delta_{pq}$. Use the first source slot as parent, the others as ordered passive slots. Both $f$ and $r_\mu$ change sign under output exchange. On invariant inputs define
\[
 A_n=(n+1)^{-1/2}\sum_{a<b\le n+1} W_{ab}:
 \HH_n(K,B,J)\longrightarrow\HH_{n+1}(K,B,J).
\]

\section{A singular-value law with an explicit error}
\begin{theorem}\label{result:theorem-2}
Count singular values on the input, including zeros. For fixed $n\ge2,J$, as $B,K\to\infty$,
\[
 \frac{\sigma(A_n)}{B\sqrt{\log K}}\Longrightarrow
 \sqrt{3n/4}\,(1-Y_n),\qquad \Pr(Y_n\le y)=y^{2n-1},\quad 0\le y\le1 .\tag{10}
\]
In fact for $L=\lfloor(B-n-e)/2\rfloor$ acting diagonally on the source,
\[
 \frac{\|A_n^*A_n-3n(\log K)L(L+1)\|_{\HS}}{B^2\sqrt{d_n}}=O_{n,J}(1).\tag{11}
\]
\end{theorem}

\textit{Proof.} The coefficient at relative exponents $(\nu+1,\nu)$ or $(\nu,\nu+1)$ in the normalized relative basis is $(-1)^\nu\sqrt{\nu+1}$, with $0\le\nu<L$. The images of the two parent signs under a fixed ordered split are orthogonal, since common output signs would require different relative weight modes. Write $H_j=\sum_{i=1}^j1/i$. For a parent of index $s$ the sign sum is
\[
 S_s=\sum_{i=1}^{s-1}\left(\frac{s}{i(s-i)}+\frac{2i^3}{(s-i)s^3}\right)
 =4H_{s-1}-\frac{3(s-1)}s-\frac{(s-1)(2s-1)}{3s^2}.
\]
Here $H_0=0$. For fixed parent sign, equal signs give $s/(i(s-i))$. The two mixed contributions are $i^3/((s-i)s^3)$ and its reflection, explaining the factor two after summation. The same-pair part of $A_n^*A_n$ is exactly $\tfrac34 L(L+1)\sum_j S_{k_j}$ on the symmetric input. Indeed the marked input slot averages over $n$ parents. The three scalar factors before this average are $\binom{n+1}{2}/(n+1)$ from the pair count, $3$ from the bracket and $L(L+1)/2$ from summing $\nu+1$. Since $S_s=4\log s+O(1)$ and $K^{-1}\sum_{s=1}^K\log^2(K/s)=O(1)$, the resulting error in (11) is bounded. One may overcount using ordered inputs with bounded representation multiplicity and use (2).

For distinct output pairs retain ordered input index lists on both sides. These lists determine the entire output tuple whenever compatible. For overlapping pairs the two lists contain $(a+b,c)$ and $(a+c,b)$, and for disjoint pairs they contain $(a+b,c,d)$ and $(c+d,a,b)$, aside from unchanged slots. Thus no composition sum occurs inside a fixed matrix block. Its squared Hilbert--Schmidt norm is bounded by
\[
 C_n B^{2n-1}B^4(1/a+1/b)(1/c+1/d)
\]
with shared labels identified. This follows from the rank bound for fixed labels and the two ordered split norms. For a fixed split of indices $a,b$ the sum of squared weights is bounded by $C(1/a+1/b)$ by the definition of $w$, and the relative expansion has squared norm $L(L+1)/2$. For overlapping pairs the sum of weights is $O_n(K^{n-1})$ by $2uv\le u^2+v^2$ and $\sum a^{-2}<\infty$. For disjoint pairs it is $O_n(K^{n-2}\log^2 K)$ by summing two distinct reciprocal labels first. Compression does not increase this norm. Equations (11), (2) and Hoffman--Wielandt~\cite{hw} for squared singular values now imply (10). The normalized norms are bounded by the same-pair bound and Cauchy--Schwarz over the finite set of pairs.\fin

\section{Removing the radial exponential}
\begin{theorem}\label{result:theorem-3}
For every $n\ge2$, $B\ge0$ and $K\ge n+1$, the rank satisfies
\[
 0\le d_n(K,B-2,J)-\rank A_n
 \le C_{n,J} K^{n-1}(1+B)^{2n-3} .\tag{12}
\]
For $K=n$ the split is zero. For $K<n$ the source is empty. If $n=2$ and $K\ge3$ the difference in (12) vanishes identically.
\end{theorem}

\subsection{A graded form}
Work in the quotient by monomials above each total-degree cutoff. Multiplication by $\exp(-\sum x_i y_i)$ is invertible there, preserves circle weight and commutes with all slot permutations. Under a split the sum in its exponent gains exactly $r_+r_-$. Writing $T_j$ for this multiplication in order $j$ and $A_n^{\rm hom}$ for the split without the exponential, one has $A_n T_n=T_{n+1}A_n^{\rm hom}$. This identity removes the exponential simultaneously in all pairs. The resulting map raises degree by one. Truncation commutes with this identity in the required sense, since discarded homogeneous terms cannot return to a lower degree. A source degree $e$ is eligible precisely when $e\le B-n-2$. Let $F_{\rm top}$ be the sum of the source degrees $e>B-n-2$ and let $N_e=\ker(A_n^{\rm hom}|_e)$ on an eligible degree. The identity gives
\[
 \ker A_n=T_n\left(F_{\rm top}\oplus\bigoplus_{e\le B-n-2}N_e\right).
\]
The triangular map preserves $F_{\rm top}$. Modulo that subspace the representative of a relation is the eligible truncation of $T_n$ applied to its homogeneous representative.

Write $x_i^\pm=\sqrt{k_i}z_i^\pm$. The parent argument is the weighted mean of the output slots. Up to one common minus sign, the split multiplier is
\[
 f^{pab}(z_i^\mu-z_j^\mu)
 \begin{cases}
 1,& h=g=t,\\
 (k_i/s)^2,&h=-g,\ t=h,\\
 (k_j/s)^2,&h=-g,\ t=g.
 \end{cases}\tag{13}
\]
The adjoint in the original polynomial inner product of the homogeneous split first differentiates the relative variable once and then sets it to zero, with the pair centre unchanged. The scalar $w$ and the contraction by $f$ accompany this derivative.

\subsection{Interpolation of first derivatives}
Fix an ordered parent with some $k\ge2$, split that slot, and give both output slots its sign. Work before projecting the target, using the adjoint of the sum with invariant input. Use the output test polynomial consisting of the matching linear relative factor times a lifted tangential polynomial times
\[
 \prod_{\{i,j\}\ne\{a,b\}}(z_i^+-z_j^+)^2
 \quad\hbox{or its minus-variable counterpart}.
\]
For the chosen edge take the linear factor with the selected relative exponent, that is, the one paired nontrivially with the corresponding normal derivative. Every other first normal derivative vanishes on its own face. On the selected face the linear factor vanishes, so only its derivative contributes. This leaves a nonzero scalar times the restricted product and the desired polynomial. The sign selects a unique parent and contraction with $f$ is onto. Projecting the test to permutation and group invariants yields the symmetrization of this single contribution by equivariance. At each ordered parent choose one slot of index at least two. This puts all the projected multiples in the image. Indeed the sum of the ordered edges intertwines permutation and group averaging. Starting with a test of degree $e+1$ for eligible input degree $e$ therefore requires no extra budget. The common scaling of the adjoint sum is nonzero.

The restricted products have degree $D=2(\binom{n+1}2-1)$ in disjoint variable sets. In bidegree $(p,q)$ the quotient dimension is $(h_p-h_{p-D})(h_q-h_{q-D})$, $h_p=\binom{p+n-1}{n-1}$ for $p\ge0$ and zero otherwise. Summing over fixed $p-q$ costs $O_n((1+B)^{2n-3})$. Summing over ordered indices, signs and basis indices of $V$ gives (12). Indeed the two restricted products form a regular sequence since they are nonzero polynomials in disjoint sets of variables. Each difference of the $h$ terms grows as $O_n((1+p)^{n-2})$ in its own degree. Projection cannot increase this codimension bound.\fin

\section{Exact two-to-three rank and a three-slot obstruction}
\textit{Proof of the equality in Theorem 3.} Fix an output triple of indices $k_1,k_2,k_3$. By irreducibility the input invariant is proportional to $\delta^{ab}$ so the three cyclic tensor factors coincide. Remove the total weighted centre $Z$, which is unchanged by merging, and put $v_l=z_l-Z$ with $\sum k_lv_l=0$. Work coefficientwise in both centre variables and fix the remaining homogeneous degree $r$. Each parent with passive slot $l$ has a polynomial $P_{l,t,h_l}(v_l)$ of two variables of degree $r$. We even allow the three lists to be independent. A zero output imposes for every sign triple
\[
 \sum_{(i,j,l)\ {\rm cyclic}}\ \sum_t
 b_{ij,t}(v_i^\mu-v_j^\mu)\,P_{l,t,h_l}(v_l)=0,\tag{14}
\]
where $b$ is the scalar coefficient in (13), zero when forbidden.

Set $v_l=s_l u$ with $\sum k_ls_l=0$ and $u_+u_-\ne0$. Each term becomes $(s_i-s_j)s_l^r D_l(u)$ with $D_l$ a tensor on the eight sign triples. Taking $s_i=s_j\ne0$ successively gives $D_1=D_2=D_3$. In this substitution the edge joining the equal scalars drops out. The other two prefactors are opposite and nonzero, for every $r\ge0$. We now use these common values without any restriction on $r$.

\subsection{Sign equations in every degree}
Consider any pair $i,j$, writing $s=k_i+k_j$. The values with the lone minus sign at $i$ or $j$ are $u_-P_{i,+,-}$ and $u_-P_{j,+,-}$ from equal output slots. For the mixed pair $i,j$ these values are the two weighted sums of $u_+P_{l,+,+}$ and $u_-P_{l,-,+}$ with coefficients $(k_i/s)^2,(k_j/s)^2$ interchanged. The all-plus component implies $P_{l,+,+}=P_{+,+}$ independent of $l$, and similarly for $P_{-,-}$.

For the two nonconstant sign patterns let $U_i$ be the common component of the three $D_l$ with a lone minus at $i$, divided by $u_-$. Let $V_i$ be the component with a lone plus at $i$, divided by $u_+$. Thus the equal-sign edges give $U_i=P_{i,+,-}$ and $V_i=P_{i,-,+}$. Put
\[
 X=(u_+/u_-)P_{+,+},\qquad Y=(u_-/u_+)P_{-,-}.
\]
With $a=(k_i/s)^2$, $b=(k_j/s)^2$, the mixed equations become
\[
 U_i=bX+aV_l,\quad U_j=aX+bV_l,\quad
 V_i=bY+aU_l,\quad V_j=aY+bU_l.
\]
Indeed the unscaled lone-minus term is $b u_+ P_{+,+}+a u_- P_{l,-,+}$, whereas the equal-sign edge giving the lone-plus component at $l$ has factor $u_+$. The separate divisions are essential when $u_+\ne u_-$. No symmetry between unequal indices is used.

\subsection{Elimination and exceptional triples}
Take $\eta=\pm1$, $R_i=U_i+\eta V_i$ and $T=X+\eta Y$. Write $i,j,l$ for the three positive indices in the following identity. Substituting $R_l$ back in $R_i$ with the same middle label $j$ gives
\[
 R_i=\frac{j[(j+l)^2+\eta i^2]}{K(jK+2il)}T .
\]
Exchange $j,l$ in this formula. Choose $i\ne K/2$ with $j\ne l$, possible in every nonconstant triple. The bracket is nonzero and the fractions differ since $2i(j^2-l^2)\ne0$. Thus both $T$ vanish, then all $R_i$ vanish. This completes the unequal case in every degree. To see the choice of $i$ directly, for a repeated index choose one of its occurrences. With three distinct indices at most one can equal $K/2$.

\paragraph{Three equal indices.}
In this case $4U_i=X+V_l$, $4V_i=Y+U_l$ for all distinct $i,l$. Thus each list is constant in its slot index, and
\[
 U=(4X+Y)/15,\qquad V=(X+4Y)/15.
\]
In particular $X=4U-V$ and $Y=4V-U$ are polynomials. For $r=0$ this forces both same-sign entries to vanish by divisibility, and then $U=V=0$.

For $r\ge1$ put $v_i=(x_i,y_i)$, so that $\sum x_i=\sum y_i=0$. In the all-plus equation set $y_1=y_2=y$ and $y_3=-2y$. It reduces to
$3y(P_{+,+}(x_1,y)-P_{+,+}(x_2,y))=0$.
Thus $P_{+,+}(x,y)=A y^r$ by homogeneity. Reversing the signs gives $P_{-,-}(x,y)=B_0 x^r$. At $r=2$ the all-plus equation at $(y_1,y_2,y_3)=(1,-1,0)$ is $-2A=0$, and its reflection gives $B_0=0$.

For the remaining degrees use signs $(+,+,-)$ and put $v_1=(x,y)$, $v_2=(w,y)$, $v_3=(-x-w,-2y)$. Edge $12$ vanishes. Multiplying (14) by four gives
\[
 0=(w-x)Ay^r+3y\big(V(x,y)-V(w,y)\big).
\]
Here $15V(x,y)=Axy^{r-1}+4B_0yx^{r-1}$. Substitution leaves
\[
 0=A(w-x)y^r+B_0 y^2(x^{r-1}-w^{r-1}).
\]
For $r\ge3$ the two powers of $y$ are distinct, so $A=B_0=0$. For $r=1$ this first gives $A=0$ and reflection gives $B_0=0$. Thus all four entries vanish identically, for each of the three lists. Every feasible two-slot input at $K\ge3$ has an index at least two and occurs in such an output equation. This proves Theorem 3.\fin

\paragraph{Independent arithmetic check.}
For $k_1=k_2=k_3$ and $r=0,1,3$ substitute $v_3=-v_1-v_2$ into (14), multiply by four and take monomial coefficients. For each list and pair of signs the code orders the columns as $v_-^a v_+^{r-a}$, $0\le a\le r$. The following table gives modular elimination data for these integer matrices.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}\toprule
$r$ & Rows generated & Columns & Rank modulo 101 & Product of pivots modulo 101\\\midrule
0&28&12&12&96\\1&74&24&24&13\\3&268&48&48&11\\\bottomrule
\end{tabular}
\end{center}
\texttt{exceptional.py} generates the rows and records swaps with first-available pivots. Full column rank modulo 101 implies injectivity in characteristic zero. These tests are redundant for the proof. They provide small checks on the signs in (14).

\subsection{A systematic obstruction at three slots}
At $K=4$ every three-slot input has indices $(2,1,1)$ up to permutation. Let $U$ be the adjoint-valued one-slot space at index 2 and $L:U\to{\rm Sym}^2(V_1)$ the homogeneous split into two unit indices, with $V_1$ including all one-slot variables. It is injective before truncation by the equal-sign components of (13), the independent centre coordinate and injectivity of the bracket adjoint.
Take any invariant in $\wedge^2 U$ of total degree $\le B-6$ and weight $J$. Map $u\wedge v$ to $u\otimes Lv-v\otimes Lu$. This is injective by $L$, has degree $\le B-5$, and its next split vanishes because the product of the two output pairs is commutative. Only the index-2 slot can split. Undo the triangular change of basis. This constructs a kernel modulo the excluded degrees. In the original coordinates project the transformed vectors to the eligible degrees. This preserves injectivity by triangularity, since excluded degrees are already annihilated.

\paragraph{A kernel vector in the two coordinate systems.}
At $(K,B,J)=(4,8,0)$ take the exterior relation from two constant parent slots with opposite signs, contracted with the invariant bilinear form. Denote its homogeneous degree-one image in the three-slot source by $p$. The following evaluation shows that the transport in the kernel formula is necessary. Use raw commutators and $\tr$ for the contraction, omitting the same nonzero normalization from all terms. For output signs $(+,+,-,-)$ let $l_t(ij)$ be the signed-coordinate difference times the positive scalar in (13), zero for a forbidden sign. Set
\[
 u_{ij}=-\tfrac12(z_i^+-z_j^+)(z_i^--z_j^-),\qquad
 F_{ij,kl}=\tr([X_i,X_j][X_k,X_l])
 \big(l_+(ij)l_-(kl)-l_-(ij)l_+(kl)\big).
\]
For each of the three pairings choose an orientation $ij|kl$ with $i<j$, $k<l$, $i=1$. Complementary edges cancel at degree two. At degree four the original split of $p$ gives $\sum F_{ij,kl}(u_{ij}-u_{kl})$. At $X_1=X_3=E_{12}$, $X_2=X_4=E_{21}$ and $z_1=z_2=(0,0)$, $z_3=(0,1)$, $z_4=(1,1)$ the three contributions are $0,0,1/16$ in the order $12|34,13|24,14|23$. Thus $A_n^{\rm hom}p=0$ while $A_np\ne0$ here with $n=3$. On multiplying $p$ by $T_3$, the new source quadratic and $u_{ij}$ add to the same output radial polynomial on every edge. Complementary terms then cancel at degree four as well. The script \texttt{kernel\_transport.py} verifies the polynomial cancellations over $\mathbb Q$.
\section{Exact deficits and sharpness in the degree bound}\label{sec:defect}
To compute the exterior-square dimension, subtract the trace of the transposition from the ordered dimension and divide by two. The unique two-slot invariant tensor up to scale is symmetric. With $P,Q$ denoting the total bidegrees, each fixed ordered pair of signs gives $(P+1)(Q+1)$ monomials. A fixed point of exchange must have equal signs and even $P,Q$. Consequently the deficit at $K=4$ is bounded below by
\[
 b(B,J)=\frac12\sum_{\substack{h_1,h_2=\pm1,\ P,Q\ge0\\ P+Q\le B-6\\
 P-Q+h_1+h_2=J}}\big[(P+1)(Q+1)-\ind_{h_1=h_2,\ P,Q\ {\rm even}}\big].
\]
Since $b(B,J)\sim2\beta_2 B^3=B^3/12$ at fixed $J$, the $B$ exponent in (12) is sharp for $n=3$ uniformly over admissible $K$. This does not imply sharpness along every joint limit.

\subsection{A rational audit independent of the representation diagonalization}
At $J=0$ exact elimination gives
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$B$ & Allowed input & $d$-channel rank & $f$-channel rank & Total & $b(B,0)$\\\midrule
6 &18&10 of 10&7 of 8&17&1\\
8 &146&78 of 78&61 of 68&139&7\\\bottomrule
\end{tabular}
\end{center}
The decomposition of $V^{\otimes2}$ gives exactly two independent trilinear invariants, the symmetric $d$ and the alternating $f$. To reproduce the calculation, use monomials for the two passive slots, symmetrized or antisymmetrized. Scale the index-2 parent monomial of degree $r$ by $2^{r/2}$. In the exponential form its centre factors become $(x_i+x_j)^p(y_i+y_j)^q$. The relative factor, after a common normalization, is the appropriate difference, times 4 for equal or 1 for mixed signs, times
\[
 \sum_{\nu\ge0}\frac{(-1)^\nu}{2^\nu\nu!}(x_i-x_j)^\nu(y_i-y_j)^\nu
\]
truncated to the remaining degree. Sum over the six choices $i<j$, with passive slots $l,m$. The invariant tensor coordinates are the cyclic words in
$\tr([T_i,T_j](T_lT_m\pm T_mT_l))$. They follow by contracting two generators, with the trace part killed by the commutator. The six cyclic traces are independent on traceless complex $3\times3$ matrices. Assign $E_{12},E_{23},E_{32},E_{21}$ in any desired cyclic order. Only that cycle has nonzero trace. Reversal separates the two signs. This proves the rational coordinate test is faithful.
\texttt{defect.py} forms the corresponding sparse rational matrix $M$ and eliminates $M^tM$, whose real kernel equals that of $M$. Its output includes the kernel coordinates. We next prove that these are all the extra relations at this index.

\paragraph{A direct test of the change of coordinates.}
As a separate check, \texttt{direct\_three.py} contracts the merged matrix commutator against the symmetric and alternating cubic forms on traceless matrices. It evaluates the homogeneous and exponential outputs at the same points modulo 1009 and 2003. It also checks the truncated product identity for the two orders of applying the radial factors. For example at $(K,B,J)=(4,8,2)$ both evaluation matrices have rank 109 on 114 columns. At $(5,8,0)$ both have rank 292 on 292 columns. Each evaluation gives a rank lower bound, and the general upper bounds give equality in these examples. The eight finite examples serve as checks only.

\section{Exhaustion of the kernel at total index four}
\begin{theorem}[computer-assisted]\label{result:theorem-4-computer-assisted}
For every integer $B$ and every $J$,
\[
  \rank A_3(4,B,J)=d_3(4,B-2,J)-b(B,J).
\]
Here negative budgets give zero. The proof uses a finite generation argument followed by small integer rank tests. The finite part is independent of the maximum $B$ of interest.
\end{theorem}

\subsection{Dual modules}
Work with the homogeneous split obtained from (13) in the untruncated polynomial ring and take graded adjoints in the polynomial inner product. Write $a,b,c$ for the two-component variables of the index-2 parent and the two unit passive slots, scaled as $z$ in (13). Write $M_+$ and $M_-$ for polynomials with three sign indices, symmetric or alternating under simultaneous interchange of $b,c$ and their signs. These are the $d$ and $f$ inputs, respectively. The subscripts on $M$ denote permutation symmetry of the passive slots. Put $M=M_+\oplus M_-$.

Let $\mathcal R$ be the ring of polynomials in four unit slots symmetric separately in the four plus variables and the four minus variables. It acts on $M$ by restriction to $(a,a,b,c)$. Let $I$ be the image in $M$ of the graded adjoint of the three-to-four split. This is an $\mathcal R$-submodule. In each term of that adjoint a normal derivative is taken at coincidence. The normal derivative of the multiplier is zero there by reflection, leaving just its common restriction. Word reversal separates the two images.

On $M_-$ write $z=(b+c)/2$, $u=(b-c)/2$. Let $D_0$ merge the two passive slots by the adjoint of their homogeneous split, retaining the two parent signs in order. It is a fixed surjection on the coefficient of the linear terms in $u$, and vanishes on all other $u$ degrees. Indeed at equal indices the contraction of $f$ with $f$ gives $3\delta$, and equal output signs and the matching normal coordinate provide a right inverse for each parent sign. Rescaling the coordinates multiplies that inverse by a constant. Up to a common nonzero scalar the adjoint of the exterior-square embedding is
\[
 D=\operatorname{Alt}_{(a,z)}D_0
\]
on $M_-$, and zero on $M_+$. Here the exchange includes both signs. The invariant tensor of two parents is symmetric in the two adjoint indices. The new ring restriction is $(a,a,z,z)$. These maps are module maps by the same derivative argument. We have $I\subseteq\ker D$. Equality is equivalent, degree by degree, to exhaustion of the primal kernel by the exterior construction, by finite-dimensional orthogonal complementation.

\subsection{Generators of the compatibility conditions}
In a single variable family the polynomial $F(T)=(T-a)^2(T-b)(T-c)$ has coefficients in the restricted ring. The monic equation $F'(a)/4=0$ reduces powers of $a$ to degree at most two. Over the ring enlarged by $a$, both $b+c$ and $bc$ are available from the first two elementary coefficients. Eliminate $c$, then reduce $b$ to degree one using its quadratic. In both variable families together this generates the full polynomial space over $\mathcal R$ in degrees at most six. Projection to either passive slot symmetry preserves generation and degree. In particular it settles the generation bound for $M_+$.

For $\ker D_0$ put $J_u=(u_+,u_-)^2$. The submodule $M_-\cap J_u$ is generated by the passive-antisymmetrizations of $u_i u_j$ times the preceding polynomial generators, hence in degrees at most eight. This is legitimate because $\mathcal R$ preserves the passive symmetry. Modulo $J_u$, every multiplier from $\mathcal R$ has no linear term in $u$. Its action therefore factors through its restriction at $u=0$. This restricted ring is
\[
 S_0=\mathbb C[a_++z_+,a_+z_+,a_-+z_-,a_-z_-].
\]
Indeed the first elementary symmetric function restricts to $2(a+z)$ and the second to $(a+z)^2+2az$ in either family. The polynomial ring in $a_+,z_+,a_-,z_-$ is free over $S_0$ with basis $a_+^i a_-^j$, $i,j\in\{0,1\}$. The constant and linear $u$ coefficients in $\ker D_0$ are a fixed nullspace of sign and derivative coefficients tensored with this polynomial ring. They are consequently generated modulo $J_u$ in degrees at most three. Lift their $S_0$ multipliers to $\mathcal R$; the error belongs to $M_-\cap J_u$, already covered by the degree-eight generators. All lifts remain in $\ker D_0$, because the multiplier has zero first normal derivative.

Finally $D_0(\ker D)$ consists of symmetric functions of two parents with their signs. Averaging the same four-element free basis over the simultaneous parent exchange gives generators over $S_0$ in degrees at most two. The fixed linear right inverse in $u$ lifts them to elements of $\ker D$ in degrees at most three. Subtracting $\mathcal R$ multiples of these lifts leaves an element of $\ker D_0$. Thus $\ker D$ is generated in degrees at most eight. The reduction respects homogeneous degrees and precedes the decomposition into circle weights.

\boxx{\textbf{Finite implication.} Checking equality $I=\ker D$ in degrees $0,\ldots,8$ checks it as an equality of modules. All circle weights must be included at each tested degree. The truncated change of basis then transfers the rank to every budget.}
The module calculation uses the special index pattern $(2,1,1)$, for which neither passive slot can split.

\subsection{Finite certificates for Theorem 4}
For $E=0,\ldots,8$ test $J=-E-3,-E-1,\ldots,E+3$, a total of 72 pairs. The two choices of invariant tensor give 144 matrices including empty ones. The displayed sums are over $J$ separately at each degree. The right-hand column counts antisymmetric parent pairs at degree $E-1$.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$E$ & $d$ inputs & $d$ rank & $f$ inputs & $f$ rank & Exterior\\\midrule
0&6&6&2&2&0\\
1&28&28&20&19&1\\
2&94&94&74&66&8\\
3&240&240&208&190&18\\
4&532&532&476&436&40\\
5&1,048&1,048&968&901&67\\
6&1,908&1,908&1,788&1,676&112\\
7&3,248&3,248&3,088&2,924&164\\
8&5,258&5,258&5,038&4,798&240\\\midrule
Total&12,362&12,362&11,662&11,012&650\\\bottomrule
\end{tabular}
\end{center}

\subsection{Two reproducible lower bounds}
Use the trace coordinate $(1,2,3,4)$ from the trace expansion. Dropping other coordinates only weakens a rank lower bound. Each selected pair must be adjacent in that cyclic word. For the first computation use divided powers $x^p y^q/(p!q!)$ and absorb $\sqrt2$ powers into parent columns. At output counts $(p_i,q_i)$ and signs $h_i$ run over cyclically oriented adjacent pairs $i,j$, with both possible parent signs $t$. Ignore $|\mu|\ne1$. The parent exponents are $(p_i+p_j-\ind_{\mu=1},q_i+q_j-\ind_{\mu=-1})$. The entry is
\[
 (4\ind_{h_i=h_j}+\ind_{h_i\ne h_j})
 \begin{cases}p_i-p_j,&\mu=1,\\ q_i-q_j,&\mu=-1,\end{cases}
\]
times the sign for sorting passive slots in their cyclic order. Skip forbidden identical alternating passive slots. The differences follow by multiplying the divided powers of a sum by one difference. Duplicate terms in a row are added. The program \texttt{finite.cpp} uses modulus 1009, retaining at least one cyclic representative. For the alternating columns a duplicated passive label is excluded before elimination.

Independently \texttt{audit.py} uses ordinary monomials, expands the commutator for every pair and extracts the same trace coordinate, and eliminates modulo 101. The two ranks agree for all 144 matrices. Every lower bound attains the analytic upper bound from the exterior construction. Thus $I=\ker D$ through degree eight and the module argument proves Theorem 4.\fin

\section{A finite test uniform in total index}
\begin{theorem}\label{result:theorem-5}
At fixed $n,K$ the split is injective on all eligible degrees for every $B,J$ if and only if the homogeneous map obtained from (13) is injective on all weight components of input degrees $0\le E\le n(n-1)$.
\end{theorem}

\subsection{Proof of the uniform test}
Introduce a common abstract polynomial ring acting on every composition tuple via the weighted power sums
\[
 p_{\pm,r}=\sum_i k_i(z_i^\pm)^r,\qquad 1\le r\le n.
\]
Use the same range of $r$ on the output with $n+1$ slots. Restriction at a pair collision gives the input power sum because the indices add. Its first normal derivative vanishes because in the normalized variables the two derivative coefficients at equality are proportional to $\sqrt{k_i}$ and $\sqrt{k_j}$, orthogonal to the relative direction. Hence the graded adjoint image is a submodule of the full input.

The finite-module criterion used here is the positive-weight case of
\cite[Proposition~2.6]{bc}. We recall its argument to make the uniform
generator-degree bound explicit.

In either variable family, the only common zero of the first $n$ weighted sums over $\mathbb C$ is the origin. Group the distinct nonzero coordinates into values $w_1,\ldots,w_m$ with strictly positive total weights. The equations of orders $1,\ldots,m$ give an invertible Vandermonde matrix times an invertible diagonal matrix annihilating these weights, impossible for $m>0$. The sums are therefore homogeneous parameters in a polynomial ring and form a regular sequence by Cohen--Macaulayness \cite{eis}. The quotient Hilbert series is
\[
 \prod_{r=1}^n(1-t^r)/(1-t)^n
 =\prod_{r=1}^n(1+t+\cdots+t^{r-1}).
\]
It has degree $n(n-1)/2$. Lifting a homogeneous quotient basis and reducing by degree generates the whole space over the power sums. Tensor the two variable families, sum over all ordered labels and project to invariants. The bound becomes $n(n-1)$. If the image contains every generator then it equals the input. Conversely a missing low-degree direction witnesses noninjectivity of the primal split on that degree. This proves the test.\fin

\boxx{\textbf{Interpretation.} At fixed tensor order the height of the injectivity test is independent of both cutoffs. Its width still grows with the composition count. A failed test does not classify the higher kernel. The exterior-square analysis at total index four supplies the extra compatibility condition in that case.}

\begin{corollary}[the first eligible budget in every order]\label{result:corollary-the-first-eligible-budget-in-every-order}
For every $n\ge2$ and $K\ge n+1$, the homogeneous split is injective on transverse degree zero, already on permutation-symmetric tensors before taking group invariants. Consequently, for every $J$,
\[
               \rank A_n(K,n+2,J)=d_n(K,n,J).
\]
\end{corollary}

\textit{Proof.} Identify the symmetric tensor algebra of constant transverse modes with the polynomial algebra on independent matrices $X_{k,h}\in\mathfrak{sl}_3(\mathbb C)$ by the nondegenerate trace pairing. A state $F$ of order $n$ has ordinary polynomial degree $n$ in these variables; each such factor has index $k$. The homogeneous split acts, up to an order-dependent nonzero scalar, by applying its one-slot rule to each factor and summing: multiplication in the symmetric algebra symmetrizes the ordered tensors. On a constant state every output has exactly one transverse linear variable. Write $Y_{i,h,\mu}$ for its test matrix at index $i$, sign $h$ and coordinate $\mu\in\{+,-\}$.

Let $s\ge2$ be the largest index occurring in $F$ and set $i=s-1$. Only a parent at $s$ with partner index one can produce a $Y_{i,h,\mu}$. Put $A=X_{1,+}$, $D=X_{1,-}$, and let $G_+,G_-$ be the trace gradients of $F$ in $X_{s,+},X_{s,-}$. The vanishing of the four linear coefficients gives, after suppressing common nonzero scalars,
\[
 \begin{aligned}
 {}[D,G_+]&=0, & [A,G_-]&=0,\\
 [A,G_+]+s^{-2}[D,G_-]&=0,&
 [D,G_-]+s^{-2}[A,G_+]&=0 .
 \end{aligned}
\]
Indeed, for $(h,\mu)=(+,+),(-,-)$ only a mixed-sign pair occurs with the differentiated slot matching the parent sign; its factor is $(i/s)^2$. For $(+,-),(-,+)$ the equal-sign term has factor one and the mixed-sign term has factor $1/s^2$ by (13). Interchanging the two ordered output legs changes the signs of both the bracket and the relative difference. Thus the two orientations add, including $i=1$.

Since $1-s^{-4}\ne0$, both gradients commute with $A$ and $D$. A generic pair in $\mathfrak{sl}_3$ has zero joint centralizer there: for $A=\operatorname{diag}(1,0,-1)$ a commuting matrix is diagonal, and commutation with $D=E_{12}+E_{23}$ makes its diagonal entries equal. Full column rank of the two stacked commutator maps is a Zariski-open condition. The polynomial gradients therefore vanish identically, including at nongeneric pairs. In characteristic zero $F$ is independent of $X_{s,\pm}$. Descending removes every index above one, which is impossible for a nonzero order-$n$ polynomial of index $K>n$. The budget $n+2$ admits only degree zero after the top two layers are removed, giving the rank formula. The finite checks in \texttt{constant\_layer.py} construct the ordered degree-one coefficients directly, including a commuting-pair negative control.\fin

\section{An all-index rank theorem from five labelled packets}
\label{sec:packets}
\begin{theorem}[computer-assisted]\label{result:theorem-6-computer-assisted}
For every $K\ge5$ and every $B,J$,
\[
 \rank A_3(K,B,J)=d_3(K,B-2,J).
\]
The size of the exact certificate is independent of all three parameters.
\end{theorem}

\subsection{Cyclic equations}
It suffices to work with the homogeneous operator (13) on untruncated polynomials, since each eligible degree has room for its image. Separate the two invariant tensors $d$ and $f$ by reversal of cyclic words as in Section~\ref{sec:defect}. Write $\epsilon=1$ for $d$ and $-1$ for $f$. Let $P$ be the coefficient of the chosen tensor on an ordered triple of slots. Permuting the slots of $P$, including their labels and variables, multiplies it by $\epsilon$ for each transposition. Use coefficients in the ordered tensor product throughout. In particular, no orbit-size factors are introduced when indices coincide.

For any cyclic order of four output slots the corresponding trace coefficient of a zero image gives
\[
\sum_{(i,j,k,l)\ {\rm cyclic}}\ \sum_t
 b_{ij,t}(z_i^\mu-z_j^\mu)
 P_{s_{ij},k_k,k_l}^{t,h_k,h_l}
 (\bar z_{ij},z_k,z_l)=0,\qquad
 \bar z_{ij}=\frac{k_i z_i+k_j z_j}{s_{ij}},
 \tag{15}
\]
where $s_{ij}=k_i+k_j$, $\mu=t-h_i-h_j$, and $b_{ij,t}$ is the scalar in (13), zero for inadmissible signs. Here $k_k$ denotes the index at slot $k$. The sum uses the four rotations of the chosen word. Indeed a commutator contributes exactly when its letters are adjacent. Reversing them negates the difference, and exchanging the remaining letters produces precisely the symmetry sign of $P$. This explains the common orientation in (15).

\subsection{Closing a finite system under merges}
Put $m=K-4$. Give five distinguishable packets the respective indices $(1,1,1,1,m)$ and independent variables $X_a^+,X_a^-$. For a block $S$ write $w_S$ for its index sum, $X_S=\sum_{a\in S}X_a$ and $z_S=X_S/w_S$. Merging blocks takes precisely the weighted mean in (15).
For each of the 25 partitions into three nonempty blocks, order the blocks by least packet label and regard the eight evaluations of $P$ at these blocks as separate unknowns. Any actual solution supplies such a vector of length 200, even if some evaluations are related.

For each of the ten partitions into four blocks take (15) for every sign string, using cyclic orders $0123,0213,0132$ if $\epsilon=1$ and just the first two if $\epsilon=-1$. Slots are numbered from zero in least-label order. This defines a matrix over the rational function field of the ten $X$ variables. We prove full column rank by specializing its coefficients at
\[
 X^+=X^-=(1,2,3,4,0).
\]
At this specialization simultaneous sign reversal commutes with the system. Split by its eigenvalue $\eta=\pm1$. With bits $0,1$ for $-,+$, encode an input by $q=\sum_{r=0}^2 2^r h'_r$ using the bits $h'_r$. Replace $q\ge4$ by $7-q$ and multiply by $\eta$. Retain output strings whose first bit is zero. Each matrix now has 100 columns and either 240 or 160 rows.

Multiply each row by the product of its four indices, and each column by the square of the product of its three indices. An edge on blocks $i,j,k,l$ contributes, up to sorting and reversal signs,
\[
 (X_iw_j-X_jw_i)\,v^2 w_k^3 w_l^3,
 \quad v=\begin{cases}w_i+w_j,&h_i=h_j,\\
 w_i,&h_i\ne h_j,\ t=h_i,\\
 w_j,&h_i\ne h_j,\ t=h_j.
 \end{cases}
\]
Here $X$ denotes either specialized component. Only one block contains the fifth packet. If the fifth packet is passive, only one cubic factor varies. Otherwise the first factor is at most linear and $v^2$ is at most quadratic. Each entry therefore has degree at most three in $m$, and each maximal minor has degree at most 300.

\subsection{Integer certificate}
Order the partitions lexicographically decreasing by tuples of block masks, packet one being the least significant bit. Within each four-block partition use the displayed cyclic orders and then the lexicographic sign strings. Within each three-block partition order the columns by increasing representative code. For each matrix choose 100 rows by sparse elimination modulo 1009 at $m=17$. Let $D(m)$ be their determinant in the stored order. The exact results are
\begin{center}
\begin{tabular}{@{}ccrrrrr@{}}\toprule
$\epsilon$&$\eta$&Rows available&$\deg D$&Start $s$&Sign of $D(s)$&Earlier tests\\\midrule
$+$&$+$&240&286&6&$-$&5\\
$+$&$-$&240&286&2&$+$&1\\
$-$&$+$&160&287&3&$+$&2\\
$-$&$-$&160&287&3&$-$&2\\
\bottomrule\end{tabular}
\end{center}
For each row of the table the supplementary file \texttt{witness.json} supplies the selected row indices, coefficients $a_j=\Delta^jD(s)$ and alternative minors for the earlier positive integers. The following are the precise finite checks.
\begin{enumerate}
\item Check $a_0\ne0$, $a_j a_0\ge0$ for every $j$, and at most 301 coefficients. For $r=0,\ldots,300$ check by integer determinants that
$D(s+r)=\sum_j a_j\binom rj$.
\item At each $1\le m<s$ check that the alternative determinant has its indicated nonzero residue modulo 1009.
\end{enumerate}
The first check gives a polynomial identity by the degree bound. Indeed, both sides are polynomials of degree at most 300 in $r$, and they agree at 301 distinct integers. For every nonnegative integer $r$ all binomial coefficients are nonnegative and the constant contribution cannot cancel. This establishes nonvanishing for the entire integer tail. The finite part comprises 1,204 integer determinant evaluations and ten additional residue tests. The generator uses sparse elimination with row-content cancellation. An independent checker enumerates restricted-growth strings, expands all six pair commutators, clears rational denominators and evaluates the selected determinants by fraction-free elimination \cite{bareiss}. It verifies the binomial evaluations by updating each difference by the next higher difference in increasing order.

Consequently for each fixed $m\ge1$ the original matrix has full column rank over the rational function field. This step uses specialization only on the matrix. Vanishing of a polynomial vector on the specialized line alone would be insufficient. Every evaluation of $P$ in the system now vanishes identically in the ten free variables. The three block means are jointly surjective since their blocks are nonempty and disjoint. Thus $P$ vanishes as a polynomial for every represented index triple, in particular $(1,1,K-2)$ and $(1,2,K-3)$.

\subsection{Propagation to every composition}
First consider $(1,b,c)$ with $3\le b\le c$. Induct on $b$ and use the cyclic output $(1,b-1,1,c)$ with slots now numbered $1$ through $4$. Edges $34,41$ give the known triple $(1,b-1,c+1)$. Set $z_2=z_3$ in both components to kill edge $23$. On edge $12$ take both signs equal to the desired parent sign. Its coefficient is a nonzero linear form, and the arguments
$((z_1+(b-1)z_2)/b,z_2,z_4)$ vary freely. The polynomial ring has no zero divisors, so every component vanishes.

Next induct lexicographically on sorted triples $(a,b,c)$ with $2\le a\le b\le c$. Use the cyclic output $(1,b-1,a,c)$. Edges $23,34$ leave an index one. Edge $41$ gives the rearrangement of $(b-1,a,c+1)$, strictly earlier even when $a=b$. Only edge $12$ remains. Equal signs and surjectivity of the merged coordinates again give $P=0$. This proves Theorem 6.\fin
\subsection{A four-packet refinement and a specialization pitfall}
Five packets give a single uniform proof for both trilinear tensors. The number can be reduced in the symmetric branch. The qualification about the branch is essential.

\begin{refinement}[four-packet refinement; computer-assisted]\label{result:proposition-four-packet-refinement-computer-assisted}
Take four distinguishable packets of weights $(1,1,1,m)$, where $m\ge2$ is integral. For each of their six partitions into three nonempty blocks introduce the eight independent sign evaluations as in (15), hence 48 columns. Use the three cyclic orders $0123,0213,0132$ and all 16 output sign strings in the symmetric branch. Its $48\times48$ matrix has full column rank over $\mathbb Q(X_1^+,\ldots,X_4^+,X_1^-,\ldots,X_4^-)$ for every such $m$.
In the alternating branch only the first two cyclic orders are independent, giving 32 rows and 48 columns. Therefore four packets cannot close that branch when these evaluations are treated as independent unknowns. This row-count statement does not exclude a different argument using polynomial compatibility between evaluations.
\end{refinement}

\par\noindent\textit{Proof and exact certificate.}
For each block $S$ put $w_S=\sum_{i\in S}w_i$ and $z_S^\pm=X_S^\pm/w_S$, where $X_S^\pm=\sum_{i\in S}X_i^\pm$. Order blocks by their least label. Enumerate partitions by taking, in decreasing binary-mask order, the blocks containing the least unused label. Order signs lexicographically, encode columns by $\sum_{r=0}^2 2^r h'_r$ with $h'_r\in\{0,1\}$, and impose (15). Clearing denominators by the row and column factors used above makes an edge entry
\[
 \epsilon^{\operatorname{inv}(\pi)}
 (X_i^\mu w_j-X_j^\mu w_i)v^2w_k^3w_l^3,
\]
where $\pi$ sorts the merged three blocks, $\epsilon=+1$ in the symmetric branch, and $v$ is the same active weight as in the five-packet construction. Each entry has degree at most three in $m$. At
\[
 X^+=(1,2,3,5),\qquad X^-=(7,11,13,17)
\]
the determinant $D(m)$ therefore has degree at most 144. Exact interpolation at $m=0,\ldots,144$ yields
\[
 D(m)=2^{56}m^{84}(m-1)(m+1)^{14}R_{39}(m),\qquad R_{39}\in\mathbb Z[m],\quad\deg R_{39}=39.
\]
The file \texttt{four\_packet/certificate.json} contains every coefficient and the 145 integer evaluations. The value at $m=0$ is taken in the cleared polynomial matrix; it does not define an operator with a zero packet weight. The generator recomputes each evaluation from the matrix, rather than using stored samples. Multiplication of the recorded factors verifies the displayed identity, and direct determinants at $m=145,173$ provide independent points outside the interpolation set. At the integers $m=2,\ldots,12$ the signs of $R_{39}$ are
\[
 +,-,+,+,-,+,+,-,-,-,-.
\]
Also $R_{39}(13)>0$, and exact Sturm root counting gives no real root in $[13,\infty)$. Thus the determinant is nonzero for every integer $m\ge2$. As in the proof of Theorem 6, specialization establishes invertibility of the coefficient matrix over the function field; it does not merely test the values of an unknown solution. The block means are independent, so the corresponding symmetric-branch evaluations vanish identically. The starting triples $(1,1,K-2)$ and $(1,2,K-3)$ are both represented, and the same propagation proves the symmetric part of Theorem 6 using four packets. The alternating conclusion follows from the row count.\fin

\paragraph{Why coincident coordinate lists give the wrong generic conclusion.}
At $X^+=X^-=(1,2,3,0)$ simultaneous sign reversal splits the system into eigenvalues $\eta=\pm1$. The exact ranks on this line, for every integer $m\ge2$, are
\begin{center}\small
\begin{tabular}{@{}ccrrr@{}}\toprule
$\epsilon$&$\eta$&Rows&Columns&Rank\\\midrule
$+$&$+$&24&24&23\\
$+$&$-$&24&24&23\\
$-$&$+$&16&24&15\\
$-$&$-$&16&24&15\\\bottomrule
\end{tabular}
\end{center}
For completeness, these special-line ranks are also certified in the distribution. Each block has a nonzero polynomial left relation, proving a generic rank at most 23 or 15 on this line, and hence the same bound at every specialization because its larger minors vanish identically. With deterministic first-available row and column pivots at $m=17$ modulo 1009, maximal minors have the following factors, up to a nonzero constant and overall sign:
\[
\begin{aligned}
D_{++}&=m^{53}(m-1)^4(m+1)^5(m+2)^4(5m-9)(m^2+1),\\
D_{+-}&=m^{53}(m-1)^5(m+1)^5(m+2)^4(5m^2-4m+5),\\
D_{-+}&=m^{34}(m-1)^4(m+1)^4(m+2)^3,\\
D_{--}&=m^{34}(m-1)^3(m+1)^3(m+2)^3(m^2+1).
\end{aligned}
\]
The first two identities use 70 exact determinant values and the last two use 46, matching the degree bounds $3\cdot23$ and $3\cdot15$; all are checked again at $m=101$. Their factors are nonzero at every integer $m\ge2$. These lower bounds prove the table, but the symmetric rank 46 on this line is not its generic rank, which is 48 by the proposition. The independent rational-entry reconstruction in \texttt{four\_packet/independent\_matrix.py} checks the cleared matrix directly against (15). It also attains alternating rank 32 at several independent-coordinate probes; this finite observation is not needed for the all-parameter row-count obstruction.

\section{Two spectral scales in a graded direct sum}
Consider the direct sum of orders $2,\ldots,n+1$. In each order $j$ include the operator $\CC_j$, and between adjacent orders include $\gamma A_j$ and its adjoint for fixed real $\gamma\ne0$. Arbitrary self-adjoint corrections of rank $o(d_n)$ are allowed, in particular any blocks coupling orders two steps apart. Write $d=d_n$, $M=M_C(n+1)$ and $H$ for this sum.
\begin{theorem}\label{result:theorem-7}
For this block sum the rank is $2d+M+o(d)$, where $M/d\to n v_{n+1}/(2a_n)$. The largest $d$ and smallest $d$ eigenvalues, scaled by $B\sqrt{\log K}$, have weak limits given by $+|\gamma|$ and $-|\gamma|$ times (10), respectively. Remove these two tails and all exact zeros. The remaining measure scaled by $B$ converges weakly to (5) with tensor order $n+1$. Unbounded corrections of small rank are admitted for these weak statements only.
\end{theorem}

\textit{Proof.} All lower compressions and all lower splits together have rank $o(d)$ by (2). For the top compression use the constant-split compression $R_C=PR$. We claim
\[
 \|R_CA_n\|_{\HS}^2\lesssim_n d\,B^3\frac{\log^2(2K)}K .\tag{16}
\]
For the same pair, the relative weights $\pm1$ are annihilated by the weight-zero restriction. For distinct pairs the source list with one merged pair and the target list with the other merged pair uniquely determine the composition tuple, just as in Theorem 2. Before symmetry projection each block has rank $O(B^{2n-1})$. Its squared norm is at most $C B^3(1/a+1/b)/(s-1)$ where $a,b$ are the split indices and $s$ is the other pair sum. This uses (1) and the normalized constant projection. If the pairs share a slot, use $s-1\ge c$ for the unshared slot $c$ of the restricting pair. The same bound holds for disjoint pairs. Summing the resulting two distinct reciprocal labels gives $O(K^{n-2}\log^2(2K))$, proving (16).

Let $Q$ project onto the range of $A_n$. By (10), the left singular vectors below threshold $B$ among the nonzero singular values span $o(d)$ dimensions. On the other vectors use (16) divided by $B^2$ to bound $\|R_CQ_{\rm high}\|_{\HS}^2=o(dB)$. Since $\|R_C\|=O(\sqrt B)$ and $\|G_C\|=O(1)$, one obtains $\|\CC_{n+1}Q\|_{\HS}=o(B\sqrt d)$. Thus replacing $\CC_{n+1}$ by $(I-Q)\CC_{n+1}(I-Q)$ costs $o(B\sqrt d)$ in Hilbert--Schmidt norm.
The new sum splits orthogonally into signed singular values and the restriction of $(I-Q)\CC_{n+1}(I-Q)$ to $Q^\perp$. The latter has rank at most $M$ and retains law (5) after padding to $M$ entries. Indeed one may first compare both matrices on the common ambient space and remove the same number of zero eigenvalues from each list. Equivalently, the difference of normalized sums for a Lipschitz test function vanishing at zero is bounded by the Hilbert--Schmidt error times $\sqrt{2M}/(MB)$ by Hoffman--Wielandt, since at most $2M$ positions contribute.

All but $o(d)$ entries of each signed singular list lie outside any fixed multiple of $B$ by (10). The compression norm is bounded by such a multiple. At any fixed nonzero threshold on the $B$ scale, Hoffman--Wielandt limits changes of counts to $o(d)$ for the comparison with the orthogonal compression, by first excluding an interval of relative width $\varepsilon$ around it and then taking $\varepsilon\downarrow0$ using the continuous law (5). The same argument on the larger scale applies at nonzero thresholds there. Rank perturbations change each half-line count by at most their rank. In detail, write $F$ for the continuous distribution function in (5) at order $n+1$. At any fixed $t>0$, the counts above $tB$ and below $-tB$ are $d+M(1-F(t))+o(d)$ and $d+MF(-t)+o(d)$, respectively. Their sum bounds the rank from below as $t$ decreases to zero. Subadditivity gives the matching upper bound $2d+M+o(d)$. After removing the two lists of length $d$, the counts at these thresholds lose $d+o(d)$ each. The remaining nonzero mass has size $M+o(d)$ and the limiting distribution has no atom at zero. This also proves the assertions about trimming the two tails.\fin

\subsection{The full restriction in the block sum}
If $\EE_j$ replaces $\CC_j$ throughout, (2) gives $M_E(n+1)/d_n\sim K u_{n+1}/a_n$. Every block outside the last diagonal block, taken together, contributes rank $O(d_n)$ because the earlier spaces have that total dimension. Thus the rank is asymptotic to $M_E(n+1)$ and the nonzero weak law is (4) with order $n+1$. These arguments leave the extreme eigenvalues and the smallest positive singular value undetermined.

\section{The exact four-slot defect at total index five}
\label{sec:four}
Let $V_j$ now denote the entire polynomial space of one slot of index $j$, including the two signs and the adjoint factor. Put $U=V_2$ and write $L:U\to\operatorname{Sym}^2V_1$ for the graded split. We work first without cutoffs. For $e\ge0$ let
\[
 c_e(J)=\sum_{h_1,h_2,h_3=\pm1}\ 
 \sum_{\substack{p+q=e,\ p,q\ge0\\p-q+\sum h_i=J}}
 \binom{p+2}2\binom{q+2}2,
 \qquad c_e(J)=0\quad(e<0).
\]

\begin{theorem}[computer-assisted]\label{result:theorem-8-computer-assisted}
For all $B,J$,
\[
 \rank A_4(5,B,J)=d_4(5,B-2,J)-\sum_{e=0}^{B-7}c_e(J).
 \tag{17}
\]
Before undoing the triangular change of coordinates, the eligible kernel is precisely the invariant part of the image of
\[
 \Psi:\bigwedge^2 U\otimes V_1\longrightarrow U\otimes\operatorname{Sym}^3V_1,
 \quad (u\wedge v)\otimes w\mapsto u\otimes (Lv)w-v\otimes (Lu)w.
 \tag{18}
\]
In particular the defect is $B^5/80+O_J(B^4)$ for fixed $J$.
\end{theorem}

\subsection{A two-slot observation and the exact complex}
We need an extension of the proof of Theorem 3. Without imposing group invariance, splitting on the symmetric two-slot space is still injective in eligible degrees at every total index at least three. To see this, fix all three output basis indices. For each cyclic edge, absorb the bracket contraction of the two-slot coefficient into the corresponding $P_{l,t,h_l}$ of (14). These are three arbitrary scalar lists. Every step of the proof of (14), including the equal-index elimination, treats those lists as independent. Thus every contracted coefficient is zero. Varying the two basis indices of the active edge recovers the parent by injectivity of the bracket adjoint. The argument also works with a passive auxiliary vector space.

The case of index three gives injectivity of $U\otimes V_1\to\operatorname{Sym}^3 V_1$, $v\otimes w\mapsto(Lv)w$. Tensor it with $U$ and precompose with antisymmetrization to obtain injectivity of (18). The next split kills its image by commutativity. The trilinear invariants consist of one symmetric and one alternating tensor. Therefore the multiplicity from the first two factors of (18) is the sum of the symmetric and alternating dimensions of their scalar labels, which equals the ordered dimension. Including the third slot yields $c_e(J)$. The split and (18) each increase degree by one, so the eligible cutoff on the domain of (18) is $B-7$. The leading term follows as in (2) from $8\beta_3=1/80$.

\subsection{Why only degrees zero through eight are needed}
Take the graded adjoints. Write $M$ for the invariant four-slot space at index five and $N$ for the invariant domain in (18), shifted up one degree. Let $D=\Psi^*:M\to N$ and $I$ be the image of the adjoint of the next homogeneous split. Then $D$ is onto and $I\subseteq\ker D$. To prove equality introduce the polynomial ring
\[
 R=\mathbb C[t_{ij}:1\le i+j\le4,\ i,j\ge0],\qquad
 t_{ij}\longmapsto\sum_l k_l(z_l^+)^i(z_l^-)^j ,
 \quad\deg t_{ij}=i+j.
\]
Use the index patterns $(1,1,1,1,1)$, $(2,1,1,1)$ and $(2,2,1)$ respectively. The first normal derivative of each mixed moment in each of the two coordinate families vanishes at a coincidence, by the same weighted cancellation as for a pure power. Thus both adjoints are $R$-linear. Let $\mathfrak m=R_{>0}$. The exact sequence for tensoring $0\to\ker D\to M\to N\to0$ with $R/\mathfrak m$ contains
\[
 \operatorname{Tor}_1^R(N,\mathbb C)\longrightarrow
 (\ker D)/\mathfrak m(\ker D)\longrightarrow M/\mathfrak m M .
 \tag{19}
\]
We bound the two outside terms before the invariant projections, which are homogeneous $R$-linear direct summands.

For $M$, eliminate the two linear moments by solving for the final unit slot in each coordinate family. Multiply the remaining moments of degrees two to four by all monomials of complementary degree to seven. In the resulting six variables the coefficient matrix spans all $\binom{12}5=792$ monomials of degree seven modulo 1009. Hence also over $\mathbb C$ the quotient vanishes in all degrees at least seven.

For $N$, initially omit the degree shift. In each coordinate family the first three pure moments are a regular sequence by the argument in Theorem 5. The Koszul complex on these six parameters therefore has homology only in degree zero. Tensor with the Koszul complex of the remaining parameters and take the first homology. Equivalently one works over the quotient $Q$ by the six pure parameters, with the eight remaining moments $g_j$ of degrees $d_j$ (one of degree two, two of degree three and five of degree four). The Hilbert vector of $Q$ is
$(1,4,8,10,8,4,1)$. For total degree $d>7$ the only potentially nonzero first chain spaces occur at $d=8,9,10$. The second boundary has the following ranks modulo 1009.
\begin{center}
\begin{tabular}{@{}rrr@{}}\toprule
$d$&$\dim\bigoplus_j Q_{d-d_j}$&Rank of second boundary\\\midrule
8&49&49\\9&22&22\\10&5&5\\\bottomrule
\end{tabular}
\end{center}
For clarity, eliminate the last unit slot by $x_3=-2x_1-2x_2$ in either family. In each degree reduce ordinary monomials modulo the multiples of the four remaining pure relations. For each $i<j$ and each quotient basis monomial $v$ of degree $d-d_i-d_j$, take the column $v(g_j e_i-g_i e_j)$ reduced by those same pivots. These are exactly the checks in \texttt{generation.py}. The quotient dimensions are unchanged over the residue field, as the displayed Hilbert vector is checked by elimination there too. To make the lifting step explicit, in each needed degree the selected nonzero pivot minors of the pure-relation matrices are units in $\mathbb Z_{(1009)}$. The remaining monomials give the same free quotient basis there and over $\mathbb Q$, since the rational Hilbert vector is already fixed by the regular sequence. Reducing each Koszul column in these bases therefore uses only denominators prime to 1009. A full-row-rank boundary minor modulo 1009 is a nonzero rational minor, so its rank also holds in characteristic zero. Restoring the shift gives vanishing of the first Tor term in (19) above degree eight. By graded Nakayama, $\ker D$ is generated in degrees at most eight. The ring argument uses a regular sequence in the full polynomial module. It requires no Cohen--Macaulay assumption on the image algebra of mixed moments.

\subsection{Finite lower bounds in relative coordinates}
The common centre $Z=\sum k_l z_l/5$ is unchanged by a merge. Each space factors as the free polynomial space in $Z^+,Z^-$ times its restriction to $Z=0$. Both primal maps are the identity on this common polynomial factor. This follows term by term from translation covariance of the weighted mean and the difference. Thus exactness in relative degrees through eight suffices for ordinary degrees through eight.

Write $P(x,y,t)=(t+t^{-1})/((1-xy)(1-x/y))$, where $x$ counts degree, $y$ counts exponent difference and $t$ counts signs. In the following coefficient rule set $t=y$. The character of the four-slot invariant tensors restricted to the three passive permutations has values $8,0,-1$ on identity, transposition and three-cycle. One obtains these by the Weyl constant term
\[
 [u^0v^0](1-u)(1-v)(1-uv)
 \prod_{r\in p}(2+u^r+u^{-r}+v^r+v^{-r}+(uv)^r+(uv)^{-r})
\]
at cycle lists $(1,1,1,1),(1,1,2),(1,3)$. Put $P_j=P(x^j,y^j,y^j)$. The input and relation dimensions at relative degree $E$ and weight $J$ are the coefficients of $x^E y^J$ in
\[
 (1-xy)(1-x/y)\frac{P_1(8P_1^3-2P_3)}6,
 \qquad (1-xy)(1-x/y)xP_1^3,
\]
respectively. The factor $x$ accounts for (18).

On the input hyperplane the three passive coordinate pairs are free. Take their monomials with the three full passive labels in sorted order, and both parent signs. With $A$ the parent matrix and $B,C,D$ the passive matrices use the six forms $\tr(ABCD)$ in all passive orders and the three forms $\tr(AB)\tr(CD)$ obtained by choosing the partner of $A$. Symmetrize simultaneously over the passive slots. Dependence in this column list does not invalidate a lower bound. For an output pair $i<j$ insert $[X_i,X_j]$ into the parent matrix, assign the remaining three matrices in all matching orders, and multiply by $4(z_i^\mu-z_j^\mu)$ for equal signs or the unscaled difference for mixed signs. A common nonzero factor has been removed. Since no parent coordinate occurs in these monomials, all other factors are simply passive evaluations.

The test matrices $X_i$ are selected from the six off-diagonal matrix units and two diagonal matrices with diagonals $(1,-1,0)$ and $(0,1,-1)$. The script \texttt{order4.py} retains 27 independent evaluation rows on the list of commutator forms. Completeness of this row selection is unnecessary. Each row used in \texttt{relative.cpp} combines these evaluations linearly over a prime field, at a specified output sign string and four pairs of coordinate values with the fifth pair set to minus their sum. The sampling only chooses linear functionals. No probability estimate enters the proof. The integer elimination in \texttt{relative.py} and \texttt{relative.cpp} gives the following totals, restoring negative weights by simultaneous coordinate and sign reversal.
\begin{center}
\begin{tabular}{@{}rrrr@{}}\toprule
$E$&Relative dimension&Dimension from (18)&Rank modulo 101 and 103\\\midrule
0&20&0&20\\
1&128&8&120\\
2&448&32&416\\
3&1,192&80&1,112\\
4&2,688&160&2,528\\
5&5,376&280&5,096\\
6&9,852&448&9,404\\
7&16,896&672&16,224\\
8&27,456&960&26,496\\\bottomrule
\end{tabular}
\end{center}
The 43 nonnegative-weight tests each attain the upper bound. All entries lift to integer linear combinations of evaluations of integer polynomial columns, so a full lower bound modulo either prime suffices. A second calculation, \texttt{order4.cpp}, instead takes coefficients in all five slots using divided powers and works modulo 1009 through ordinary degree eight. The last two degrees of this redundant test can be run separately. This proves $I=\ker D$ through degree eight. Equation (19) proves equality in every degree, and taking graded orthogonal complements establishes (17).\fin

\section{The graded defect in arbitrary order}
Let $\Delta_{n,K}=d_n(K,B-2,J)-\rank A_n(K,B,J)$. The next results concern fixed $n,K,J$ and increasing $B$. In particular their constants need not be uniform in $K$.

\begin{theorem}\label{result:theorem-9}
For fixed $K\ge n+1$, the entire table of graded defects is the coefficient table of an effectively computable rational function. At fixed $J$ the budget defect is eventually quasipolynomial, with a period dividing $2\operatorname{lcm}(1,\ldots,n+1)$. For $n\ge3$ one has
\[
 \begin{split}
 \Delta_{n,n+1}&=w_n(B,J)+O_{n,J}((1+B)^{2n-5}),\\
 \Delta_{n,K}&=O_{n,K,J}((1+B)^{2n-5})\quad(K\ge n+2),
 \end{split}\tag{20}
\]
where $w_n$ counts invariant vectors of weight $J$ and degree at most $B-n-3$ in
$\bigwedge^2 V_2\otimes\operatorname{Sym}^{n-3} V_1$.
In particular
\[
 w_n(B,J)\sim\frac{2^{n-1}a_{n-1}\beta_{n-1}}{2(n-3)!} B^{2n-3}.
\]
For every $d\ge1$, $n\ge d+2$ one has
$\Delta_{n,n+d}\gtrsim_{n,d,J}B^{2(n-d)-1}$. Thus the second exponent in (20) is sharp at $K=n+2$ for every $n\ge4$.
\end{theorem}

\subsection{An effective presentation}
Let $M_j$ be the untruncated invariant polynomial module of order $j$ at total index $K$, summed over all weights. Denote the graded adjoint of the homogeneous split by $\partial:M_{n+1}\to M_n$. Use a bilinear coefficient pairing in real orthonormal bases, extended complex linearly. Thus the adjoint is a transpose. In each input bidegree, the codimension of its image equals the dimension of the corresponding primal kernel. The cokernel $H=M_n/\partial M_{n+1}$ is a module over the abstract polynomial algebra of the two sets of pure moments of orders $1,\ldots,n+1$. Use the nonnegative bidegree
\[
 (a,b)=\big((E+j+J)/2,(E+j-J)/2\big)
\]
in order $j$. The adjoint lowers both entries by one. The generator degrees are $(r,0),(0,r)$.

Here are finite instructions to compute a presentation, including relations. For each ordered index list of length $j$ lift a monomial basis modulo the first $j$ pure moments in both families. The lifts form a free basis over these $2j$ parameters by the regular-sequence Hilbert series in Theorem 5 and graded generation. Express multiplication by any remaining pure moment on those lifts by homogeneous linear algebra. The graph relations equating its formal action to the resulting matrix present the module, since every word in the extra generators reduces to a combination over the first $2j$ parameters with unique coefficients. Include the finite sign and tensor spaces. Compute group invariants as the common kernel of the infinitesimal generators and project onto permutation invariants by averaging. Equivalently, for a projection on the finite module take its image by adding the complementary projected generators as relations. Finally express $\partial$ on the lifted output generators and append the resulting columns as relations on $M_n$. All changes of basis may be made over algebraic numbers.

A module Gr\"obner basis now gives the Hilbert series by monomial counting, with denominator dividing $\prod_{r=1}^{n+1}(1-u^r)(1-v^r)$. This is a terminating algorithm, with no efficiency assertion for the elimination. Each numerator monomial contributes the product of two restricted partition functions. On $a-b=J$ the two functions have a common period dividing $\operatorname{lcm}(1,\ldots,n+1)$ in $b$ after polynomial factors are separated by partial fractions. Summing to $a+b\le B-2$ proves the stated period bound.

\subsection{Localizing the relations}
For support arguments enlarge the acting ring to the weighted mixed moments through total degree $K$. They act on every module in question and commute with the normal derivative as before. Their values label multisets of $K$ points of $\mathbb C^2$, with slot $i$ repeated $k_i$ times. Indeed for any linear form the power sums through $K$ recover its projected multiset by Newton's identities. Equality for all linear forms recovers the multiset by unique factorization of the polynomial with these projected roots. The maps from each ordered coordinate space are finite by the pure moment argument. Consequently the locus with at most $r$ distinct sites has dimension at most $2r$, since there are finitely many choices of integral multiplicities.

We detail the local test, since testing values alone could miss derivative relations. At a closed point of the moment space take all linear functionals annihilating some power of its maximal ideal. On each ordered polynomial space these are precisely the finite Taylor functionals at its finitely many preimages. Indeed the extended ideal has radical the intersection of the corresponding point ideals, some power of that radical lies in the ideal, and the Chinese remainder theorem separates the jets. Projection to invariant spaces commutes with this description. This test detects exactness of a finite module complex locally. For example a nonzero localized homology class has a nonzero functional on a finite quotient by Nakayama's lemma. The functional extends from cycles to the ambient module after increasing the power, by the Artin--Rees lemma applied to cycles modulo boundaries. Equivalently one can dualize the adic completion by continuous finite jets.

Fix distinct sites with prescribed total multiplicities. A local array is a tensor product of symmetric slot spaces, one for each site, summed over allocations of the slot counts. In Taylor coordinates the transpose of $\partial$ splits within one site at a time. To verify this, translate each coordinate by its site value in $z$ coordinates, or by $\sqrt{k_i}$ times this value in normalized coordinates. Merging sends the translated centre to the translated parent and the relative variable has translation zero. The residual Taylor pairing therefore gives exactly the original homogeneous split on the displacement variables, including the two sign choices. The identification with symmetric products can be made by sending a monomial to the average of its ordered tensors. In this convention the global homogeneous split is a nonzero scalar times the derivation sending each generator to its two-slot split. Indeed symmetrizing one fixed active pair gives the average over the $\binom{n+1}2$ pairs, and differentiating a product sums over the $n$ possible source slots. Thus local operators on distinct sites add with a common factor. All arguments can be made before taking group invariants, since the tensors in each finite jet order admit invariant projections.

At $n$ sites every site is a singleton. A singleton of multiplicity at least two can split injectively, by the equal-sign component, and its output identifies the site. At $n-1$ sites precisely one site has two slots. If its multiplicity is at least three, the output with three slots there isolates the injective unrestricted two-slot map proved in Section~\ref{sec:four}. Those source components vanish. The only possible double site now consists of two units. If another site has multiplicity at least three, splitting that singleton gives an isolated injective component, since its potential partner with two slots there has just been eliminated.

It remains to consider $q$ sites of multiplicity two and the rest of multiplicity one. Here $q=K-n+1\ge2$. For each possible double site $i$ write the component as $v_i$ and the singleton split there as $L_i$. The equations are $L_jv_i+L_iv_j=0$ for $i\ne j$, with identities on passive factors. Projection at $i$ modulo $\operatorname{im}L_i$ and injectivity at $j$ give $v_i=L_i u_i$ uniquely. Thus $u_i+u_j=0$. For $q\ge3$ all vanish. For $q=2$ there is one arbitrary tensor with opposite signs. This is exactly the image of the locally injective map (18) with $n-3$ passive unit slots. The two distinct sites distinguish the parents, so antisymmetrization imposes no further condition on that tensor.

For $K=n+1$ let $N$ denote the invariant exterior module counted in (20), with its degrees shifted up by one. A nonzero scalar multiple of (18) with $n-3$ passive unit slots is an equivariant map to $M_n$ killed by the homogeneous split, since both terms give the same product after splitting the second parent. Its transpose commutes with the moments by the normal derivative identity. Its adjoint map $M_n\to N$ induces $H\to N$. We have shown that its kernel and cokernel are supported on at most $n-2$ sites. For $K\ge n+2$ the same support bound holds for $H$ itself. This conclusion concerns all jets and hence all local multiplicities.

\subsection{From support to a fixed weight}
A finite positively graded module of dimension at most $2r$ has cumulative degree size $O((1+B)^{2r})$ by the Hilbert--Serre theorem. Here one power is saved at fixed weight. In fact the two global centre variables separate freely in every space and each map above acts as the identity on the centre factor, by orthogonal separation of the normalized centre. Hence multiplication by the first plus moment is injective on the homology modules as well. Its powers zero through $B$ send a space of weight $J$ and degree at most $B$ into disjoint weights at degree at most $2B$. This proves (20). To count $w_n$, the identity term of the signed permutation average gives the stated leading coefficient. A nonidentity permutation has at most $n-2$ cycles. Exponents are constant on each cycle, and fixing the weight removes at least one free summation. Thus every such term is $O_n((1+B)^{2n-5})$.

\subsection{Longer cancelling chains}
Write $\mathcal D$ for the derivation induced by the homogeneous one-slot split on the symmetric algebra. Multiplication by a nonzero scalar depending on order does not affect the kernel. Let $d\ge1$ and $n\ge d+2$. Choose two sites of multiplicity $d+1$, the remaining $n-d-2$ sites of multiplicity one. For singletons $a,b$ at the two larger sites take
\[
 \sum_{j=0}^d(-1)^j(\mathcal D^j a)(\mathcal D^{d-j}b).
 \tag{20a}
\]
The next application of the derivation cancels all interior terms, and $\mathcal D^{d+1}$ kills either singleton by its index. Multiply by the unit singletons, and contract the initial $r=n-d$ internal indices with a nonzero invariant, possible since $r\ge2$.

We check nonvanishing as a functional on local jets. Start with constant displacement polynomials and positive signs. The two initial
factors belong to the Taylor spaces at distinct sites. They remain distinct
even when their indices and signs agree, so odd $d$ does not force the
alternating chain to vanish. On the two large sites different $j$ have different slot counts. In the $j=0$ term the last split iterate on $b$ is injective on the internal vector. To see this, take all final signs positive. All intermediate signs are then positive as well. Evaluate with one distinguished minus coordinate equal to one and all other minus coordinates zero. Every internal vertex contributes the difference of the two child means. Only trees in which every internal vertex has the distinguished leaf below it survive. They successively attach a single leaf to the branch containing that leaf. Orient the distinguished branch first at every vertex, which changes no product because bracket and difference are both alternating. The scalar factors all have a common sign and nonzero magnitude. Assign the same matrix $Y$ to the ordinary leaves and $X$ to the distinguished leaf. The resulting bracket is a nonzero multiple of $(\operatorname{ad}Y)^d X$, up to an overall sign. A diagonal $Y$ with distinct entries and an off-diagonal matrix unit $X$ show nonvanishing. Equivariance and irreducibility then give injectivity. The different sites distinguish the two initial slots, even when the exterior sign in (20a) is negative.

Vary the $r$ sites. The functional defines a nonzero polynomial-valued map on $H$ by interpolation of jets at distinct sites. More explicitly, evaluating the finitely many fixed-order Taylor derivatives gives polynomials in the $r$ site coordinates. After simultaneous permutation averaging, the $j=0$ component has one unsplit large site and one completely split large site. Its nonzero jet cannot be cancelled by the other terms, whose slot allocations differ. Jet functionals at distinct ordered preimages are independent by the Chinese remainder theorem, and the equivariant injection just proved preserves the nonzero invariant contraction. Thus at least one polynomial matrix coefficient is nonzero. The map is linear over the moment algebra with its action by evaluation at the sites. Indeed each adjoint merge commutes with moment multiplication. Applying this fact successively reduces the assertion to evaluation on the initial singletons. This avoids any assumption about higher normal derivatives of a moment. The map has fixed degree and weight shifts since every split raises degree by one and preserves weight. Its image contains a nonzero homogeneous polynomial times the algebra on the first $r$ pure moments of the sites in both variable families. These $2r$ generators are algebraically independent by the Vandermonde Jacobian. With one weight constraint their monomials of degree at most $B$ have order $B^{2r-1}$ at every fixed weight. For a lower bound choose exponents of degrees two through $r$ in sufficiently small intervals of lengths proportional to $B$, then solve the remaining weight equation with the two degree-one exponents in $\gtrsim B$ ways. This proves the last assertion of Theorem 9.\fin

\subsection{Determination by tuples with two unit indices}
The preceding estimates used fixed $K$. An independent reduction saves two powers of $K$ in (12).

\begin{theorem}\label{result:theorem-10}
For $n\ge3$ and $K\ge n+1$, a kernel vector of the eligible homogeneous map is determined by its coefficients on tuples having at least two unit indices. Uniformly in $K,B$,
\[
 0\le \Delta_{n,K}\le C_{n,J}K^{n-3}(1+B)^{2n-3}.
 \tag{21}
\]
For the injectivity test of Theorem 5 it is enough to retain $O_n(K^{n-3})$ scalar unknowns after elimination at each tested degree, including all circle weights. The total work may be larger.
\end{theorem}

\par\noindent\textit{Proof.}
Suppose first that the coefficients on the stated tuples vanish. We prove vanishing on $(1,b,c_1,\ldots,c_{n-2})$ with $2\le b\le c_1\le\cdots\le c_{n-2}$ by increasing $b$, simultaneously for all remaining indices. Use the output
\[
 (1,b-1,1,c_1,\ldots,c_{n-2}).
\]
A merge involving a $c_i$ either leaves both displayed units or leaves one and a remaining index $b-1$. In the latter case the tuple is earlier in the induction, also when $b=2$. Only the three edges among the first three positions survive. Fix all passive signs and tensor indices, and treat passive polynomial variables as parameters. For fixed output tensor indices on the three positions, the three bracket contractions are arbitrary lists in (14). The proof of Theorem 3, applied at total $b+1$, kills each list separately. Varying the output tensor indices recovers the uncontracted coefficients. In particular the first edge kills every coefficient on the desired tuple. Repetitions among the $c_i$ do not enter this argument.

Now take a tuple with minimum $a\ge2$. Split one occurrence of $a$ into $1,a-1$. Every other merge leaves an index less than $a$. Induction on $a$ therefore leaves a single edge. The equal-sign output determines its parent and multiplication by the difference is injective, proving the assertion. Both inductions work as elimination on the linear equations with general right hand sides. Each local map used to recover the unknowns has a left inverse on its image. Retain its compatibility equations and substitute the recovered expressions in all remaining rows. For fixed degree each index tuple supports a bounded number of coefficients. The number of ordered tuples with two prescribed units is $\binom{K-3}{n-3}$, proving the column count.

To obtain the sharper budget exponent in (21), the image of the adjoint contains, for each such ordered tuple, the two projected multiples constructed in the proof of (12). A kernel vector is orthogonal to these multiples. This use of the adjoint is made in the homogeneous problem before undoing the triangular change of basis. Pairing with an invariant vector removes the projection from the other side of the inner product. Thus the coefficient on this very tuple, before any summation over tuples, lies in the orthogonal complement of the two-product ideal in the eligible degrees. The bidegree computation of (12) bounds its dimension by $O_{n,J}((1+B)^{2n-3})$. There are at most $\binom n2\binom{K-3}{n-3}$ tuples to retain. This proves (21).\fin

For example, in order four only tuples $(1,1,b,K-2-b)$ need to remain, among all four-part compositions. Extension of an assignment on these tuples still requires the compatibility equations.

\section{A second four-slot defect and its disappearance}
\label{sec:six}
At $K=6$ a second relation appears. Its two parents have index three. Write $s(B,J)$ for the dimension of the weight-$J$ part of
$(\operatorname{Sym}^2 V_3)^{\mathrm{SU}(3)}$ in degrees at most $B-8$. With
\[
 F(x,y)=\frac{y+y^{-1}}{(1-xy)(1-x/y)}
\]
this equals the coefficient of $x^{B-8}y^J$ in $(F(x,y)^2+F(x^2,y^2))/(2(1-x))$. Indeed the invariant bilinear form is symmetric. Negative exponents of $x$ give zero.

\begin{theorem}[computer-assisted]\label{result:theorem-11-computer-assisted}
For all budgets and circle weights,
\[
 \Delta_{4,6}=s(B,J),\qquad
 \Delta_{4,K}=0\quad(K\ge 7).
 \tag{22}
\]
The first defect is $B^3/12+O_J(B^2)$ for fixed $J$. On the eligible homogeneous space its kernel consists precisely of the invariant image of
\[
 a b\longmapsto (\mathcal D^2 a)b-(\mathcal D a)(\mathcal D b)+a(\mathcal D^2 b),
 \qquad a,b\in V_3 .\tag{23}
\]
The formula extends linearly from symmetric products. The degree shift is two, explaining the cutoff $B-8$.
\end{theorem}

\subsection{Separating the trace coordinates}
Represent internal invariant tensors by multilinear forms using the trace pairing. Write $[ijkl]=\tr(X_iX_jX_kX_l)$, and use analogous notation for shorter words. The trace-generation theorem for simultaneous matrix conjugation \cite[Theorem~1.3]{procesi}, restricted to traceless matrices and multilinear degree four, says that the six cyclic words and three pair products $[ij][kl]$ span the order-four invariants. Their only relation equates the sum of all six words to the sum of the three products. This follows by polarizing $\tr(X^4)=(\tr X^2)^2/2$ for traceless three-by-three matrices and checking rank eight. The dimension is eight by the pair decomposition. An explicit rank check is given below.

Negative transposition separates the sums and differences of each word and its reverse. Modulo the three pair products use the sums of $[1234],[1243]$ with their reverses for the plus part, and the differences of $[1234],[1243],[1324]$ with their reverses for the minus part. On splitting, the pair products contribute only to the space spanned by
\[
 \tr([X_i,X_j]X_k)\tr(X_lX_m)
\]
with ten choices of the unordered triple. These ten forms are independent. Work first modulo their span, imposing the two parities separately.

\paragraph{Recovery of the pair products.}
If only the pair-product coefficients remain, fix the two spectator slots of the displayed bilinear factor, including their indices and all scalar variables. The coefficient of the corresponding output form is a sum over the three cyclic merges of the other slots. This is (14), since the trilinear factor is alternating. The three-list proof applies with the spectator parameters fixed. For each input pairing choose as active pair one containing an index at least two, always possible for $K>4$. Splitting that index gives such a triple, and proves the vanishing of its coefficient. Consequently projection modulo pair products is injective on the polynomial kernel, although a single numerical specialization of the packet system need not have this property.

\subsection{Six labelled packets}
Use six positive packet weights, total $K$, and two independent variables per packet. For each partition into four blocks evaluate the input coefficient at their weighted means, with the blocks ordered by least packet. As in Theorem 6 use the sum of the packet variables divided by the block weight for each mean. Regard the evaluations as separate unknowns over the rational function field. For each partition into five blocks impose the output equations of (13) after projection as above. There are 65 input partitions and 15 output partitions. We record enough arithmetic detail to reproduce the row selection.

\begin{enumerate}
\item For the ten pairs of five letters, insert the commutator in the first position, then take the remaining three letters in all six orders. Evaluate the six cyclic words and three pair products on each list. Use the same 27 output tests as in Section~\ref{sec:four}. A single fixed pair and remaining order already give rank eight for the nine forms. The pair products across all pairs have rank ten, proving the independence used above.
\item In the plus part take the integer rows obtained by clearing denominators in a rational basis for the left nullspace of the pair-product columns. In the minus part those columns are absent by parity. For the given parent position rotate the cyclic word and sort the other positions accordingly. For the first output partition choose independent test rows on the concatenated ten insertion matrices by exact row selection. Keep the same rows throughout. There are six plus and eleven minus tests. Any subset gives necessary equations.
\item For a merge of $i,j$ with block weights $w_i,w_j$, block variable sums $X_i,X_j$ in the selected coordinate, and three other positions $k,l,u$, the cleared factor is
\[
 (X_iw_j-X_jw_i)v^2(w_kw_lw_u)^3 .
\]
Here $v$ has the same meaning as in Theorem 6. This is row scaling by the product of the five weights and column scaling by the square of the product of the four weights. Multiply by the appropriate insertion column, summing over allowed signs and all pairs.
\end{enumerate}

For six unit packets specialize the two variable lists at
$(1,5,36,48,22,74)$ and $(8,31,4,23,28,51)$. Integer elimination modulo 101 gives
\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Parity & Rows & Columns & Rank & Nullity\\\midrule
Plus & 2,880 & 2,080 & 2,040 & 40\\
Minus & 5,280 & 3,120 & 3,120 & 0\\\bottomrule
\end{tabular}
\end{center}
Thus the generic projected kernel has dimension at most 40. Here the signs on all four inputs are free. No weight restriction has yet been imposed.

\subsection{Why the 40 dimensions suffice}
Use the commutative algebra of labelled disjoint blocks. A generator carries a nonempty subset of the six packets, a sign and an internal vector. Products with overlapping subsets are set to zero. On a generator split its block into two nonempty subsets in every unordered way, with the coefficient in (13) at the corresponding means and the bracket tensor. Extend by the derivation rule. Denote this operator by $D$. It is well defined since splitting preserves the union and the product rule preserves the overlap ideal. On arrays with a fixed packet union it gives exactly the packet equations before row and column scaling. Exchanging the two children changes both alternating factors together.

Partition the six packets into two triples $A,B$. For each pair of parent signs take the invariant bilinear contraction of
\[
 (D^2 A) B-(D A)(D B)+ A(D^2 B),\tag{24}
\]
where a block letter denotes a generator with the indicated internal and sign data. This lies in the kernel since $D^3$ vanishes on a triple. The component on the partition with $A$ intact and $B$ in singletons comes only from this unordered bipartition. It detects all four parameters even modulo pair products. Indeed the sign of the unsplit parent is specified. For the other parent take all three signs equal to its sign. The two nested brackets give differences of reversed-word sums. The three cyclic contractions have just the Jacobi relation modulo pair products, since differences of the three sums span a space of dimension two. Their scalar factors are, up to the same nonzero constant,
\[
 (z_i-z_j)\big((z_i+z_j)/2-z_l\big)
\]
in the opposite coordinate, for the three cyclic choices inside $B$. They are not all identical, as is seen at $(1,0,0)$. Thus the projected vector is nonzero. Reversing all three signs detects the other parent sign without interference. The ten bipartitions therefore give 40 independent vectors. The rank bound proves that they exhaust the projected kernel over the function field.

We now descend from this field to actual polynomials. Fix the parent
signs and an unordered bipartition $A\sqcup B$. Write $z_A,z_B$ for the
two-component centres and $u,v$ for independent displacement coordinates
in the two triples, and put
$F=\mathbb C(z_A^+,z_A^-,z_B^+,z_B^-)$. Let $c_{A,B}$ be the unique
coefficient of (24) in the projected expansion, using unscaled packet
coordinates. In the component with $A$ intact, choose all three signs in
$B$ equal to its parent sign. A fixed nonzero tensor coordinate isolates
this coefficient and gives
\[
 g_B(v)c_{A,B}=p_B(z_A,z_B,v),
\]
where $g_B\ne0$ depends only on the displacements of $B$, and $p_B$ is
polynomial. Thus $c_{A,B}\in F(v)$. The component with $B$ intact gives
$c_{A,B}\in F(u)$. The two displacement families are disjoint
transcendence bases over $F$, so $F(u)\cap F(v)=F$. Choose a constant
displacement vector $v_0$ with $g_B(v_0)\ne0$. Substitution now gives
\[
 c_{A,B}=p_B(z_A,z_B,v_0)/g_B(v_0)
 \in\mathbb C[z_A^+,z_A^-,z_B^+,z_B^-].
\]
If the input is homogeneous of degree $E$, uniqueness and the degree-two
shift in (24) make this coefficient homogeneous of degree $E-2$.
The same uniqueness under circle rotations gives the required weight
after including the two parent signs. Consequently the descent respects
every degree and weight component, including the vanishing for $E<2$.
This step is essential for exhaustion in each degree.

Permutation equivariance of the original array and uniqueness force these polynomials to be the same for every bipartition up to relabelling, and symmetric under exchanging the two parent slots and signs. They therefore specify an invariant symmetric two-parent polynomial. To check normalization, send an ordinary commutative product of $j$ generators to the sum over all $j!$ assignments to the blocks with matching indices, retaining repeated assignments. This is $j!$ times the ordered coefficient in the symmetric average convention. Splitting a single generator produces twice the unordered block split under this assignment, one contribution for each ordering of the children. The derivation rule gives the same factor for a product. Applying this twice identifies (23) with (24) up to a common nonzero constant, absorbed into the two-parent polynomial. All index patterns at $K=6$ occur as packet partitions and the block means are jointly surjective. After subtracting (23) only a pair-product kernel remains, which vanishes by the preceding recovery argument. The intact-triple argument also proves injectivity of (23). The coefficient formula and (2) now give the claimed asymptotic.

\subsection{Seven packets and overlapping restrictions}
We first extend Theorem 10 to the projected equations. Inserting the commutator on one pair induces an injection from the order-four quotient to the order-five quotient. Indeed the two plus columns have rank two modulo the ten products and the three minus columns have rank three, already on the 27 tests above. The same holds for every pair by relabelling. In the three-edge step of Theorem 10, apply any linear functional on the output quotient. Its three contracted coefficient lists satisfy (14) and therefore vanish separately. Varying the functional and using the one-edge injection recovers the projected input coefficients. This proves that the projected kernel is determined by the projected tuples $(1,1,b,c)$. For an actual kernel vector the pair-product recovery then gives uniqueness of the full vector.

The remaining proof has two steps. We first kill $(1,1,1,K-3)$ and $(1,1,2,K-4)$ by seven packets. We then induct on the sum of the first three slots, keeping the fourth fixed at each step. A five-packet calculation with this spectator supplies the initial pair of unit indices for each new sum. Both calculations use just seventeen templates, irrespective of $K$.

\subsection{Removing a modular degeneracy}

All rank tests in the rest of this proof use the prime $p=17$. The packet variables are sums, not means. Work first over the integers with the cleared columns described above. For a merged block of weight $s=i+j$ write $Y=Y_i+Y_j$, $Z=Z_i+Z_j$ for its two variable sums, in the coordinate order $+,-$. Subscripts here label the two children even when their weights agree. For signs encoded by $0,1$ in order $-,+$, let $C_0,C_1$ be the two input columns for this block with all other indices fixed. Whenever this block has weight divisible by 17, replace
\[
       (C_0,C_1)\quad\text{by}\quad
       \left(\frac{Y C_0-Z C_1}{s},C_1\right).                    \tag{24a}
\]
Use this rule only for the specified residue pattern. It is invertible over the characteristic-zero function field since its determinant is $Y/s$. Most importantly the new column is an \emph{integer polynomial} in all the weights and packet variables, before specialization.

Indeed in any row in which the block is passive both terms have the factor $s^3$. If the block splits into equal signs the nonzero term has the factor $s^2$. In the mixed case the two terms, up to a common insertion entry and the passive factor, are
\[
 (s Z_i-i Z)v_0^2,\qquad (s Y_i-i Y)v_1^2,\qquad
 \{v_0,v_1\}=\{i,j\}.
\]
Since $v_0+v_1=s$, the quotient is explicitly
\[
 \frac{Y(sZ_i-iZ)v_0^2-Z(sY_i-iY)v_1^2}{s}
 =YZ_i v_0^2-ZY_i v_1^2+iYZ(v_1-v_0).
\]
It is an integer polynomial before any specialization. Together with the
passive and equal-sign cases, this proves the claim. In all applications there is at most one such block per input partition. Since the rule uses only the final block, it commutes with identification of the same input partition in different restrictions.

In a template each affected weight is exactly 17. The program computes the numerator modulo $17^2$ and divides by 17 before reduction. The polynomial identity just proved shows why this tests every positive lift with the given residues, including weights divisible by $17^2$. No division in the residue field by a vanishing block sum is involved.

\subsection{The two starting tuples}

Let $k$ be the unique representative of $K$ in $\{7,\ldots,23\}$ modulo 17. Take the following seven packet weights, then increase the last one by $K-k$.
\[
\begin{array}{c|l}
 k&\text{template}\\ \hline
 7\text{ through }19 &(1,1,1,1,1,1,k-6)\\
 20 &(1,1,1,1,5,5,6)\\
 21 &(1,1,1,2,5,5,6)\\
 22 &(1,1,1,1,6,6,6)\\
 23 &(1,1,1,1,6,6,7)
\end{array}
\]
Both starting tuples are represented. For the second, use the first two units and either combine two more units or use the displayed two. No subset of one, two or three packets has sum divisible by 17. Hence only blocks of size four in a four-block partition can require (24a).

Use all 350 partitions into four blocks, with 32 columns per partition in the plus quotient and 48 in the minus quotient. For each of the 21 unordered pairs fuse the pair into a single packet, summing both weights and variables. The six-packet equations so obtained are precisely the rows on coarser partitions. The order of blocks agrees under this operation if the fused packet takes the position of its earlier label. Every four-block partition belongs to at least one restriction.

\paragraph{Minus quotient.}
It suffices to check the distinct sorted six-weight lists after fusion for each template. Use the two lists
\[
 U_0=(12,13,1,8,16,15),\qquad V_0=(12,9,15,11,6,16)
\]
for the six positive and negative coordinate sums, respectively. All 46 tests, counting the sorted lists separately per template, have rank 3,120 out of 3,120 columns. Relabeling is harmless here. We test each restricted system over its own rational function field, with six independent sums. It is unnecessary that the six-variable specializations agree between restrictions.

\paragraph{Plus quotient.}
For this part take common seven-packet coordinates
\[
 Y=(4,2,8,3,15,14,15),\qquad Z=(12,6,3,15,0,12,13).
\]
At these values every restricted matrix has rank 2,040 out of 2,080. Use a basis of its kernel with identity on the free coordinates. Identify the 32 input entries of each repeated four-block partition with their values at its first occurrence. The resulting matrix has
\[
  (21\cdot65-350)\cdot32=32\,480\ \text{rows},\qquad
  21\cdot40=840\ \text{columns}.
\]
Its rank is 840 in each of the seventeen cases. Thus the entire stacked system is injective modulo 17. This is a test of the stacked integer polynomial matrix after (24a), with elimination used only to compute its rank. The modular kernel bases need not lift.

Consequently in both parities the equations have full column rank over the characteristic-zero function field for every indicated lift. Undo the column operations over that field. Every projected input coefficient vanishes identically on the corresponding block means. Those means vary independently, so the two starting tuples vanish as polynomial arrays. This argument does not infer vanishing from a single evaluation of an unknown coefficient. Specialization proves injectivity of the matrix over the function field.

\subsection{Induction with one fixed slot}

Fix $K$ and consider ordered tuples $(a_1,a_2,a_3,c)$ by increasing active total $L=a_1+a_2+a_3=K-c$. At each smaller active
total, the induction hypothesis includes every spectator index and all
corresponding ordered tuples of total index $K$. The cases $L=3,4$ are the starting tuples. For $L\ge5$ write $b=L-2$. In any output with four active slots of sum $L$ and last slot $c$, merging with the last slot produces a strictly smaller active sum and therefore zero projected input. This justifies removing all such edges, also when the spectator weight occurs elsewhere.

To prove vanishing at $(1,1,b,c)$, let $r\in\{3,\ldots,19\}$ represent $b$ modulo 17. Use five active packets as follows, adding $b-r$ to the last one.
\[
\begin{array}{c|l}
 r&\text{template}\\\hline
 3\text{ through }17 &(1,1,1,1,r-2)\\
 18 &(1,1,2,2,14)\\
 19 &(1,1,1,3,15)
\end{array}
\]
Each template has two initial units, and no single or pair sum divisible by 17. Use the six-packet matrix with the spectator last, retaining only those input and output partitions in which it is a singleton. There are 25 input and 10 output partitions. Every surviving entry contains the common spectator factor $c^3$ and otherwise has no dependence on the spectator weight or variables. Remove this factor over the rationals \emph{before} reduction, equivalently taking spectator weight one. Transform only active blocks by (24a). The spectator sign is unchanged, so either fixed sign gives the same matrix.

For plus use the first five entries of $U_0,V_0$ above. For minus take the two lists $(4,9,4,3,8)$ and $(9,3,2,10,15)$. The resulting ranks in all seventeen cases are
\[
\begin{array}{c|rrr}
 &\text{rows}&\text{columns}&\text{rank}\\\hline
 +&960&400&400\\
 -&1\,760&600&600 .
\end{array}
\]
As before this proves vanishing at $(1,1,b,c)$ for all lifts. The spectator variables are independent parameters.

To finish this level, order the three active indices increasingly. For $(1,u,v)$ with $2\le u\le v$ induct on $u$, using active output $(1,u-1,1,v)$. Each merge touching $v$ leaves two units or a unit and a second part at most $u-1$. Those inputs vanish. The three remaining edges vanish separately by (14) applied to each quotient functional, with $v$ and $c$ passive. The one-edge injection recovers the desired coefficient. Finally, if the least active index is $a\ge2$, split it into $1,a-1$. Every other active merge leaves a smaller index. Induction on the minimum leaves one edge, which is injective by taking equal signs. This completes induction on $L$. Pair-product recovery now proves (22) for every $K\ge7$.\fin

\paragraph{Independent low-degree comparison.}
The script \texttt{ordinary.py} uses ordinary monomials and the nine trace forms with one relation, without packet equations. It checks the 20 nonnegative-weight cases of degrees zero through two at indices six and seven modulo 1009. At degree two and weight zero the dimension and rank are 586 and 585 at index six, and 1,172 and 1,172 at index seven. These checks are separate from the uniform proof.

\section{A finite lower bound at the singular edge}
The limiting distribution in Theorem 2 reaches zero. The next estimate controls individual positive singular values of the original map, including the exponential. Its dependence on the rank is severe.

\begin{proposition}\label{result:proposition-3}
Let $K\ge n+1$, $B\ge0$, $r=\rank A_n>0$, $L_K=\operatorname{lcm}(1,\ldots,K)$ and $q=\binom{n+1}{2}$. One can compute an integer $c_n\ge1$ depending only on $n$ such that, with
\[
 \Delta=(n+1)c_n^4 (B!)^3 L_K^{3B+4},\qquad
 M^2=3qn(B+1)^2(1+\log K),
\]
every positive singular value is in
$[\Delta^{-r/2}M^{1-r},M]$.
Moreover the squared singular values are roots of an explicitly constructible rational polynomial.
\end{proposition}

\par\noindent\textit{Proof.}
Use as internal basis the off-diagonal matrix units and the diagonal differences $E_{ii}-E_{i+1,i+1}$. The internal Gram matrix for $2\tr(X^*Y)$ is rational. The adjoint of the ordinary bracket in this metric has coefficients $-\mathrm i f^{pab}$ in the original Hermitian basis and rational entries in the new basis. The projection to group invariants is rational as well. Compute a basis for the common nullspace of the diagonal infinitesimal actions of these eight matrices, then use its Gram matrix to form the orthogonal projector. This nullspace is the fixed space because the group is connected and its complexified Lie algebra is $\mathfrak{sl}_3$.

Extend the operator by zero on the orthogonal complement of the invariant input, using group projection followed by permutation averaging. Keep the entire ordered output. In the monomial coordinates $z_i^\pm$ of (13) put $U=-\mathrm i\sqrt{n+1}\, A_n$ with this extension. Take $c_n$ divisible by the denominators of all constant tensor entries used in $U$, including the combined bracket, projection and permutation averages, and of the tensor Gram matrix in order $n+1$ and inverse tensor Gram matrix in order $n$. These finite lists involve only $n$. The polynomial coefficients of $U$ now require at most the denominator
\[
 c_n B! L_K^{B+2}.
\]
Indeed the mean contributes $s^{-1}$ per parent power, (13) at most $s^{-2}$, and the order-$j$ exponential term contributes $(k_i k_l/s)^j/j!$ up to sign for a split into $i,l$. Parent degree plus $j$ is at most $B$.

For the ordered Gram matrices $G_a$, the scalar weight of a monomial is $\prod_i p_i!q_i!/k_i^{p_i+q_i}$. Thus $c_n L_K^B G_{n+1}$ and $c_n B! G_n^{-1}$ are integral. It follows that
\[
 \frac{\Delta}{n+1}G_n^{-1}U^tG_{n+1}U
\]
has integer entries. All its nonzero eigenvalues are positive and equal to $\Delta$ times the squared positive singular values of $A_n$. Their product is an integer of absolute value at least one by the characteristic polynomial. The same-pair formula in Theorem 2, $S_s\le4(1+\log K)$ and Cauchy--Schwarz over $q$ summands give $\|A_n\|^2\le M^2$. Bounding the other $r-1$ factors by $\Delta M^2$ proves the result.\fin

This bound may be far below the true scale. It neither approximates a smallest positive value numerically nor gives a matching asymptotic estimate.

\section{A sharp rate for the splitting law}\label{sec:rate}
The two cutoffs leave different signatures in (10). One comes from a harmonic sum over compositions. The other comes from the spacing of the admissible degrees. The estimates below apply to the original split, before removing the exponential.

Put $c=\sqrt{3n/4}$, $Z=c(1-Y_n)$ and $\ell=\log K$. Let $\gamma_{\rm E}$ be Euler's constant and set
\[
 \alpha_n=\gamma_{\rm E}-11/12-H_{n-1},\qquad
 R=\frac{(A_n^*A_n)^{1/2}}{B\sqrt\ell},\qquad
 R_0=\frac{2c}{B}\sqrt{L(L+1)}.
\]
In this section $R$ denotes the normalized absolute value, not a restriction map. Write $\tau$ for trace divided by $d_n$ and $\mu_X$ for the empirical eigenvalue measure of $X$, including zeros.

\begin{theorem}\label{result:theorem-12}
Fix $n\ge2$ and $J$. As $B,K\to\infty$ independently, for every $f$ with Lipschitz derivative on a common compact spectral interval,
\[
 \tau f(R)=\tau f(R_0)+\frac{\alpha_n}{2\ell}\tau\big(R_0 f'(R_0)\big)
       +O_{n,J,f}(\ell^{-2}). \tag{25}
\]
For each fixed $1\le p<\infty$, with $W_p$ the usual Wasserstein distance,
\[
 W_p(\mu_R,\mu_{R_0})\asymp_{n,J,p}\ell^{-1},\qquad
 W_p(\mu_R,\mathcal L(Z))\asymp_{n,J,p} B^{-1}+\ell^{-1}. \tag{26}
\]
More precisely the two upper bounds are $C_{n,J}p/\ell$ and $C_{n,J}(B^{-1}+p/\ell)$, with a constant independent of $p$. The lower bounds already hold for $p=1$. In particular these rates concern the singular values themselves. The estimates do not require a lower bound on the least positive singular value.
\end{theorem}

\subsection{A relative comparison}
Use inverses of $R_0$ only on its support. The complement is killed by $A_n$ and hence reduces $R$. On the support define $D$ by $R^2=R_0(I+D)R_0$ and extend $D$ by zero. We claim
\[
 \tau D^2=O(\ell^{-2}),\qquad
 \tau(g(R_0)D)=\frac{\alpha_n}{\ell}\tau g(R_0)+O(\|g\|_\infty/K)
 \quad (g(0)=0). \tag{27}
\]
The same-pair part of $I+D$ on this support is $\sum_j S_{k_j}/(4n\ell)$. The expansion
\[
 S_s=4\log s+4\gamma_{\rm E}-11/3+O(1/s)
\]
and the logarithmic second moment used in (11) give the squared error estimate for this part. For two different pairs repeat the ordered-block bound in Theorem 2, dividing each split on the right by $\sqrt{L(L+1)}$. For a fixed split, distinct input degrees give orthogonal images, since the tangential degree remains the input degree. The relative expansion after division has squared norm $1/2$ at every eligible degree. Thus the factor $B^4$ in that bound disappears, and the two normalizations leave $O(\ell^{-2})$ in squared norm after division by $d_n$. The degree multipliers commute with permutation projection. This proves the first assertion.

For the diagonal trace first take the ordered space with group invariance and insert the permutation average. Every nonidentity permutation in this trace requires repeated indices, a fraction $O_n(1/K)$ of compositions. Its normalized contribution is bounded by that fraction times a constant times $\|g\|_\infty$, since $S_s/\ell$ is bounded. The identity term separates degree and composition. For a uniform ordered positive composition write $s=k_1$. Two exact identities provide the constant in (27):
\[
 \mathbb E H_{s-1}=H_{K-1}-H_{n-1},\qquad
 \mathbb E\,s^{-1}=\frac{n-1}{K-n+1}(H_{K-1}-H_{n-2}).
\]
To prove them, the generating functions for the distinguished part are
$-z\log(1-z)/(1-z)$ and $-\log(1-z)$, respectively. Multiply by $(z/(1-z))^{n-1}$, take the coefficient of $z^K$ and divide by $\binom{K-1}{n-1}$. The coefficient rule for $-\log(1-z)(1-z)^{-a}$ follows by differentiating the binomial series in $a$. Since
$S_s=4H_{s-1}-11/3+4/s-1/(3s^2)$ and $\mathbb E s^{-2}\le\mathbb E s^{-1}$, this gives
$\mathbb E S_s=4\log K+4\alpha_n+O_n((\log K)/K)$, including the contribution from $s=1$.
These arguments apply also to the normalization $d_n$, with the identity term divided by $n!$.

For a cross term to contribute to the trace after permutation, the two source index multisets must agree. For overlapping pairs this gives $\{a+b,c'\}=\{a+c',b\}$, so $b=c'$. For disjoint pairs the equality
$\{a+b,c',d\}=\{c'+d,a,b\}$ forces $a+b=c'+d$ by comparing the largest entries, and then $\{c',d\}=\{a,b\}$. In either case the absolute trace per output tuple is at most
\[
 C_{n,J}\|g\|_\infty B^{2n-1}(1/a+1/b)/\ell
\]
by the two divided split norms and the dimension bound. In the shared case sum over $a+2b$ and the $n-2$ unchanged indices with total $K$. Fixing $a$ or $b$ leaves $O_n(K^{n-2})$ choices, also for $n=2$. In the disjoint case the constraint is $2a+2b$ plus the $n-3$ unchanged indices. The resulting reciprocal sum in either case is $O_n(K^{n-2}\ell)$. Division by (2) proves (27).

\paragraph{An all-orders formula for the ordered diagonal.}
For the ordered average above, set $T=K-1$, $D_*=\binom{T}{n-1}$ and expand the polynomial
\[
 P(s)=\frac{1}{(n-2)!}\prod_{j=1}^{n-2}(K-j-s)=\sum_{h=0}^{n-2}c_h s^h.
\]
Set missing coefficients equal to zero and write $H_T^{(2)}=\sum_{s=1}^{T}s^{-2}$. Then
\[
 D_*\,\mathbb E(s^{-2})
 =c_0 H_T^{(2)}+c_1 H_T+\sum_{h=2}^{n-2}c_h\sum_{s=1}^{T}s^{h-2}.
\]
Indeed $P(s)/D_*$ gives the probability throughout $1\le s\le T$, including the zero probabilities above the support. Dividing by $s^2$ and summing proves the identity. The product gives $c_0=\binom{T}{n-2}$ and $c_1=-c_0\sum_{j=1}^{n-2}(K-j)^{-1}$. The finite power sums are polynomials in $K$. Thus $\mathbb E S_s$ is a linear combination of $1,H_T,H_T^{(2)}$ with rational-function coefficients in $K$; the coefficient of $H_T$ is exactly
\[
 4+\frac{4(n-1)}{K-n+1}-\frac{c_1}{3D_*}.
\]
For fixed $n$ and any integer $m\ge1$, the Euler--Maclaurin expansions of the two harmonic numbers with remainders and the Laurent expansions of those rational functions give
\[
 \mathbb E S_s=4\log K+4\alpha_n+
 \sum_{j=1}^m\frac{u_{n,j}\log K+v_{n,j}}{K^j}
 +O_{n,m}\!\left(\frac{1+\log K}{K^{m+1}}\right).
\]
Here $u_{n,j}$ is rational and $v_{n,j}$ belongs to the rational span of $1,\gamma_{\rm E},\zeta(2)$. For the constant coefficient from the power sums, $c_h=O_n(K^{n-2-h})$ and $\sum_{s=1}^{T}s^{h-2}=O_n(K^{h-1})$ for $h\ge2$, so their normalized sum is $O_n(K^{-2})$. In particular
\[
 \begin{aligned}
 u_{n,1}&=4(n-1),\qquad
 u_{n,2}=4(n-1)^2+(n-1)(n-2)/3,\\
 v_{n,1}&=4(n-1)(\gamma_{\rm E}-H_{n-2})-2-(n-1)\zeta(2)/3 .
 \end{aligned}
\]
These coefficients concern the ordered same-pair term. The permutation and cross-pair terms in (27) enter separately. The file \texttt{ordered\_series.py} checks the exact harmonic reduction against the composition probabilities.

\subsection{Taking a square root at the zero edge}
Put $E=R-R_0$. On the support of $R_0$ set
$T=(I+D)^{1/2}R_0$. Then $T^*T=R^2$, so $\|T\|_1=\tr R$
even though $T$ need not be self-adjoint. The trace norm dominates
$\tr T$, and cyclicity gives the following estimate. All inverses of $R_0$
are restricted to this support and extended by zero on its complement.
Consequently
\[
 \begin{aligned}
 0\le \tau(R_0^{-1}E^2)
 &=\tau((2I+D)R_0)-2\tau R\\
 &\le\tau\big((\sqrt{I+D}-I)^2R_0\big)
 \le \|R_0\|\tau D^2 .
 \end{aligned} \tag{28}
\]
The last inequality follows from $(\sqrt{1+x}-1)^2\le x^2$ for $x\ge-1$. In particular $\tau E^2=O(\ell^{-2})$. Hoffman--Wielandt now gives the upper bound against $\mu_{R_0}$ in (26) for $1\le p\le2$. The dyadic estimate below treats $p>2$.

Apply scalar Taylor expansion in the two eigenbases of $R$ and $R_0$, weighting each pair by the squared modulus of its inner product divided by $d_n$. The linear term is $\tau(f'(R_0)E)$ and the absolute remainder is at most $\tfrac12\operatorname{Lip}(f')\tau E^2$. Expanding $R^2$ and taking a cyclic trace gives
\[
 2\tau(f'(R_0)E)=\tau(R_0 f'(R_0)D)-\tau(f'(R_0)R_0^{-1}E^2).
\]
The last term is $O_f(\ell^{-2})$ by (28). Apply (27) to $g(x)=xf'(x)$ to prove (25). For $f(x)=x$ the first correction is nonzero since $\alpha_n<0$ and $\tau R_0\to\mathbb E Z=c/(2n)$. The difference of means bounds $W_1$ from below. This proves the first estimate in (26) up to $p=2$.

\subsection{The degree mesh and the lower bound without a scale restriction}
For clarity we detail the endpoint correction in the count of degrees. Put $d=2n-2$, $\delta\in\{0,1\}$ with $\delta\equiv B-J\pmod2$, and $T=B+1-\delta$. For $L=l$ the shifted degree is $x=e+n=T-1-2l$. For a fixed ordered sign list put $m=J-\sum h_i$. When feasible, its exponent multiplicity is
\[
 \binom{(e+m)/2+n-1}{n-1}\binom{(e-m)/2+n-1}{n-1}
 =\frac{x^d+O_{n,J}((1+x)^{d-2})}{2^d((n-1)!)^2}.
\]
Indeed the offsets $2j-n\pm m$ for $1\le j\le n-1$ sum to zero. The bounded initial range of infeasible degrees changes the total by $O_{n,J}(1)$.

Assign the continuous variable $T Y_n$ to the cells $[x-1,x+1]$ of the mesh, truncated to $[0,T]$, including the final partial cell at the origin if present. Use $l=0,1,\ldots,\lfloor(T-1)/2\rfloor$ and allow zero mass for missing discrete levels. Midpoint integration of $u^d$ on each cell has the same order of error as the binomial expansion. The sum of absolute errors is $O(T^{d-1})$ before division by a quantity of order $T^{d+1}$. Repeated composition indices cost $O(1/K)$ in total variation as in (27). Hence the discrete level probabilities and the continuous cell masses differ in total variation by $O(B^{-2}+K^{-1})$. Throughout the cell the value $c(1-u/T)$ differs from $r_l=2c\sqrt{l(l+1)}/B$ by $O(1/B)$. Matching common cell mass and coupling the excess arbitrarily gives
\[
 W_2(\mu_{R_0},\mathcal L(Z))=O(B^{-1}+K^{-1/2}).
\]
This proves the upper estimates in (26) through $p=2$. For $B\ge C_0\ell$, the lower estimate follows by the triangle inequality for $W_1$ and the first estimate, taking $C_0$ sufficiently large.

Suppose now $B\le C_0\ell$. Use increasing quantiles $q,q_0,q_*$ for $\mu_R,\mu_{R_0},\mathcal L(Z)$. Fix a small $\eta>0$ and take all levels $0\le l\le\lfloor\eta B\rfloor$. Their quantile intervals for $q_0$ form an initial segment $[0,p]$ of length $p\asymp_n\eta$. The corresponding continuous intervals have endpoints at values $2cl/T,2c(l+1)/T$ of $q_*$. Passing to the corresponding discrete quantile intervals moves each probability endpoint by $O(B^{-2}+K^{-1})=o(B^{-1})$. Since the density of $Z$ is bounded above and below near zero, the upper quarter in value of each continuous cell, shortened by these endpoint errors, gives a set of measure $\gtrsim_n B^{-1}$ where $q_0=r_l$ and
\[
 q_*-q_0\ge c(2l+3/2)/T-c(2l+1)/B\ge c/(4B)
\]
for small enough $\eta$ and large $B$. Thus $\int_0^p(q_*-q_0)_+\gtrsim_n\eta/B$.

Let $P$ project onto these low levels of $R_0$. By the minimum principle, the smallest $pd_n$ eigenvalues of $R$ are bounded above, in order, by the singular values of $(I+D)^{1/2}R_0P$ on the range of $P$, in increasing order. Comparing this rectangular map to $R_0P$ by the singular-value perturbation inequality \cite{mirsky} gives
\[
 \int_0^p(q-q_0)_+^2
 \le d_n^{-1}\|((I+D)^{1/2}-I)R_0P\|_{\HS}^2
 \le C_{n,J}\eta^2/\ell^2 .
\]
Here $\|R_0P\|=O_n(\eta)$ and (27) applies. By Cauchy--Schwarz the corresponding integral of the first power is at most $C_{n,J}\eta^{3/2}/\ell$. Choose $\eta$ so small in terms of $C_0,n,J$ that this is less than half the preceding lower bound. The quantile formula for $W_1$ now gives $W_1\gtrsim_{n,J}1/B$ in this range. Thus both lower estimates in (26) hold for every $p\ge1$ by monotonicity.

\subsection{All finite transport orders}
For $p\ge2$ write $\|X\|_{p,\tau}=(d_n^{-1}\tr |X|^p)^{1/p}$, with $\|\cdot\|$ denoting operator norm. When working before symmetry projection we keep the same divisor $d_n$. The ordered space has dimension $O_{n,J}(d_n)$ by (2). We prove
\[
             \|\ell D\|_{p,\tau}\le C_{n,J}p . \tag{28a}
\]
For the same-pair term, including the subtraction of the identity on the support, the absolute entries after multiplication by $\ell$ are bounded by $C_n(1+\sum_j\log(K/k_j))$. Under uniform composition counting the fraction with $k_j\le K e^{-t}$ is $O_n(e^{-t})$ for $t\ge0$. The rank per composition is $O_{n,J}(B^{2n-1})$. Integrating the tail and using (2) proves the claim for this term, first before projection and then by contractivity.

For the other terms remove the common scalar constants. Write $V_e$ for one ordered split on edge $e$ divided on the right by $\sqrt{L(L+1)}$, zero off the support. Its norm is $O_n(\sqrt{\log(2K)})$ by the same-pair sum. It suffices to treat $V_e^*V_f$ for distinct edges before symmetry projection. As in Theorem 2, a pair of ordered source lists determines at most one common output index tuple. Internal labels and all polynomial exponents are kept inside each block.

For shared edges with child indices $(a,b)$ and $(a,c')$, retain first the tuples with $a\le\min(b,c')$. Partition them into $t\le a<2t$ for dyadic $t\ge1$, and call the corresponding block matrix $X_t$. Every nonzero block has norm $O_n(1/t)$ by the divided split estimate. In a fixed block row, choosing $a$ specifies the split of the merged index and hence the entire opposite list. The same holds in a block column. Thus there are at most $t$ blocks per row and column. This counting is on ordered compositions prior to symmetry projection. In particular repeated values cause no extra multiplicities in a fixed pair of ordered lists. Applying the scalar Schur test to the matrix of block norms and counting squared block norms gives
\[
 \|X_t\|\le C_n,\qquad
 \|X_t\|_{2,\tau}^2
 \le C_{n,J}\frac{K^{n-1}t B^{2n-1}}{d_n t^2}
 \le C'_{n,J}/t .
\]
Here and below the Hilbert--Schmidt estimates use the rank bound within one block. The inequality
$\|X\|_{p,\tau}\le\|X\|^{1-2/p}\|X\|_{2,\tau}^{2/p}$
now bounds the sum of these norms by
$C_{n,J}\sum_{j\ge0}2^{-j/p}\le C'_{n,J}p$.

On the complementary tuples, $a^{-2}\le (ab)^{-1}+(ac')^{-1}$. Thus the squared block norm is bounded by a constant times a sum of reciprocal products of two distinct slot indices. This also holds on all tuples for disjoint edges. Summing the two reciprocal factors first, with at most $O_n(K^{n-2})$ completions per pair, bounds the squared normalized Hilbert--Schmidt norm of this remainder by $C_{n,J}\log^2(2K)/K$. Its operator norm is $O_n(\log(2K))$ by subtracting the dyadic pieces from the full product. Interpolation gives $C_{n,J}\log(2K)K^{-1/p}\le C'_{n,J}p$. This proves (28a).

The singular values of $(I+D)^{1/2}R_0$ are the eigenvalues of $R$. Mirsky's inequality for the Schatten $p$-norm and $|\sqrt{1+x}-1|\le |x|$ for $x\ge-1$ give
\[
 W_p(\mu_R,\mu_{R_0})
 \le \|((I+D)^{1/2}-I)R_0\|_{p,\tau}
 \le \|R_0\|\|D\|_{p,\tau}
 \le C_{n,J}p/\ell .
\]

To compare the degree mesh for large $p$, first use the ordered degree distribution, equivalently the identity term of the permutation average after normalization. If $F(x)$ is its cumulative probability up to shifted degree $x$ on the mesh, the binomial estimate above and summation in steps of two give
\[
 F(x)=(x/T)^{d+1}+O_{n,J}\big((1+x)^d/T^{d+1}\big).
\]
Indeed the unnormalized count is a positive constant times $x^{d+1}$ with error $O_{n,J}((1+x)^d)$, and the total has the same expansion at $T$. Consequently $|T F(x)^{1/(d+1)}-x|\le C_{n,J}$ by factoring the difference of powers for $x\ge1$ and using the bound directly near zero. The preceding mesh point is only two units away. Quantile coupling with $T Y_n$ therefore moves every shifted degree by a bounded amount, up to null sets. Since $x=T-1-2l$, the resulting transport error for $r_l$ against $Z$ is $O_{n,J}(1/B)$ even in supremum norm. Returning to the invariant measure changes a mass $O_{n,J}(1/K)$ by the repeated-index estimate. Its cost in $W_p$ is at most $C_{n,J}K^{-1/p}\le C'_{n,J}p/\ell$ by bounded support. The triangle inequality proves the second upper bound. Monotonicity covers $1\le p<2$. This finishes the proof of Theorem 12.\fin

\paragraph{An exponential tail for the comparison.}
With increasing quantiles as above, there are constants $c_1,C_1>0$ depending only on $n,J$ such that
\[
 \big|\{u\in(0,1): |q(u)-q_0(u)|>t\}\big|
 \le C_1 e^{-c_1\ell t}\qquad(t>0).
\]
Indeed apply Markov's inequality with $p=\ell t/(eC_{n,J})$ when this is at least two, and enlarge the constant otherwise. This estimate concerns the fraction of the ordered list. It gives no uniform convergence claim for the extreme entries.

\subsection{A signed correction for both cutoffs}
With $\delta$ as above and $f$ as in Theorem 12, the continuous version of (25) is
\[
 \begin{aligned}
 \tau f(R)={}&\mathbb E f(Z)+
 \left(\frac{1-\delta}{B}+\frac{\alpha_n}{2\ell}\right)
 \mathbb E[Zf'(Z)]\\
 &+O_{n,J,f}\left(\frac{1+\log B}{B^2}+\ell^{-2}\right).
 \end{aligned}\tag{29}
\]
If $f'(0)=0$, the logarithm in the budget error may be omitted. Indeed replace $r_l$ by $c(2l+1)/B$, at a cost $O(1/(B(l+1)))$ per value. Each continuous cell has mass $O_n(B^{-1})$, and for $f'(0)=0$ the derivative there costs only $O_f((l+1)/B)$. The total variation error found above is $O(B^{-2}+K^{-1})$. On the rescaled variable $v=u/T$, apply the midpoint rule to $(d+1)v^d f(cT(1-v)/B)$ on the full cells. Its derivative is uniformly Lipschitz, so the summed error is $O_f(B^{-2})$. The same estimate applies to replacing each integrated cell weight by its midpoint approximation. A partial cell at the origin costs $O(B^{-d-1})$. This gives $\mathbb E f((T/B)Z)$ up to the stated errors. Expand at $T/B=1$ and replace $\tau(R_0 f'(R_0))$ in (25) by its limiting average using the preceding $W_2$ bound. The mixed error $1/(B\ell)$ is absorbed by the sum of the two squared errors. This proves (29).

For example the two first-order terms for the mean can cancel when $B-J$ is even. This is why the lower bound in (26) requires information beyond the first moment.

\section{Further questions}
The fixed-index presentation in Theorem 9 gives a terminating procedure, but its size can grow quickly with $K$. At higher orders even the contributions of the smaller support strata remain to be determined. On the analytic side Proposition 1 gives a sharp comparison for Gram matrices. Multiplication by an indefinite matrix may erase some of this discrepancy. For the restriction maps the optimal spectral distance and the extreme eigenvalues in higher orders remain open here. A separate problem is to find the sharp order of the least positive singular value of the split.
\paragraph{Data and reproducibility.}
The source distribution includes the integer matrices for the exceptional triples, the two modular tests at index four, the five-packet witness and independent verifier, and the programs for both graded generation and relative ranks at index five. Run \texttt{bash four.sh} for the four-slot proofs and \texttt{bash extended.sh} for the additional divided-power comparison at degrees seven and eight. Running \texttt{bash replay.sh} in the supplement regenerates the certificates required for the proofs. The six-packet calculation at index six uses \texttt{six.py}. The residue tests use \texttt{mod17.py} and can also be run separately with \texttt{bash residue.sh}. For a separate verification of the residue ranks, \texttt{bash alternate.sh} uses different traceless test matrices, forms the quotient by a unit minor and performs column-by-column elimination. Run \texttt{bash reproduce.sh} at the extracted root to include all optional tests. The four-packet refinement is reproduced by \texttt{four\_packet/build\_certificate.py}, \texttt{verify\_certificate.py}, \texttt{specialized\_line.py} and \texttt{independent\_matrix.py}; the top-level driver runs all four. The script \texttt{spectral\_adversarial.py} independently checks finite composition sums, local matrices and noncommuting trace identities. These finite checks support implementation accuracy and do not replace the analytic proofs of the spectral limit theorems. The script \texttt{local\_review.py} contracts finite Hermite shells directly to check (6) and enumerates the 72 exterior counts. Run \texttt{python identities.py} for symbolic checks of the two sign normalizations in (14) and finite consistency tests for Theorem 12. No external tables are required.
The additional independent programs \texttt{rank\_algebra\_r2\_checks.py}
and \texttt{spectral\_r2\_checks.py} start directly from the formulas and
import no computational module from the manuscript. They include 54 scalar
three-list rank checks through degree eight, separate coincident- and
independent-coordinate four-packet probes, 196 exact Hermite kernel
coefficient comparisons, 303 exact composition identities and 26,488
entries of the local Toeplitz decomposition. They are finite regression
and counterexample-search checks, and do not replace the all-degree or
asymptotic arguments.
The further checks in \texttt{r3\_algebra\_checks.py} independently construct
scalar three-list equations, four-packet determinants, the degree-seven
moment span and Koszul boundaries. The file \texttt{spectral\_r3\_checks.py}
constructs the original two-slot splitting matrices, checks the zero
columns and permutation covariance, and tests noncommuting square-root
identities including kernels. The root driver includes its full finite
list, also at nonzero weights. These checks have the same finite scope
and do not replace the proofs above.

\paragraph{Use of computational tools.}
AI tools assisted the mathematical investigation, proof review, literature
search, implementation, reproducibility checks and preparation of this
manuscript. Exact certificates and independently implemented finite checks
are supplied where stated. The proofs have not been formalised in a proof
assistant; finite tests do not replace the all-degree and asymptotic arguments.

\clearpage
\appendix

\section{Reproducing the results from the submission source}
\label{sec:reproduce}
The source archive contains a single \texttt{main.tex}. Its article body and
bibliography compile with a standard pdf\LaTeX{} installation including
Latin Modern. For example, run
\begin{Verbatim}[fontsize=\small]
pdflatex -halt-on-error main.tex
pdflatex -halt-on-error main.tex
\end{Verbatim}
All programs, exact certificates and reference data are embedded after the
article as inert TeX comments. They are not executed during typesetting.
The extraction code at the beginning of the source verifies the embedded
manifest and every file before writing the \texttt{reproduction} directory.
In a fresh writable directory containing the submitted \texttt{main.tex}, run
\begin{Verbatim}[fontsize=\small]
sed -n '8,33s/^% //p' main.tex | python -I
cd reproduction
bash reproduce.sh
\end{Verbatim}
The recovered \texttt{main.tex} is the article body. The root
\texttt{README.md} maps each calculation to the statements above, and
\texttt{SHA256SUMS} lists the exact input bytes. Keep Python and C++
assertions enabled. The suite creates fresh output directories and leaves
the distributed reference data unchanged. Reproduction requires no external
data or network access. The interpreter, numerical libraries and compiler
are runtime dependencies, specified in the extracted documentation. The root
\texttt{requirements.txt} pins the Python libraries for both suites.

For the four-packet determinant, the full entry point rebuilds all 145
interpolation samples from the defining matrix and compares the regenerated
certificate byte for byte. The standalone certificate verifier checks the
stored sample data; that invocation alone does not perform the full rebuild.
The entry point also runs the independent sign, modular-rank, divided-power,
Hermite and noncommuting-matrix checks listed in the documentation.
Its successful final line is
\begin{Verbatim}[fontsize=\small]
ALL RANK AND SPECTRUM CHECKS PASSED
\end{Verbatim}
The finite computations certify the specified integer and rational
identities and rank bounds. The proofs in the main text provide the
extension to all degrees, indices and limiting regimes.

The root entry point also runs all additional renewed-review diagnostics
in a separate fresh working copy before its final success message. To rerun
only those diagnostics, use
\begin{Verbatim}[fontsize=\small]
bash supplement/independent_review/replay.sh
\end{Verbatim}
The documentation identifies every finite test, exact or numerical, and
includes claim-by-claim proof reviews and the actual literature-access limits.
One invocation of the root entry point runs all executable checks distributed
with this submission. These tests do not replace the proofs of the general
statements.


\begin{thebibliography}{99}
\raggedright
\bibitem{bareiss} E. H. Bareiss, Sylvester's identity and multistep integer-preserving Gaussian elimination, \emph{Math. Comp.} \textbf{22} (1968), 565--578.

\bibitem{bc} A. Brookner, D. Corwin, P. Etingof and S. V. Sam, On Cohen--Macaulayness of $S_n$-invariant subspace arrangements, \emph{Int. Math. Res. Not. IMRN} (2016), no.~7, 2104--2126. \href{https://doi.org/10.1093/imrn/rnv200}{doi:10.1093/imrn/rnv200}. \ar{1410.5096}.

\bibitem{dittner} P. Dittner, Invariant tensors in $\mathrm{SU}(3)$, \emph{Commun. Math. Phys.} \textbf{22} (1971), 238--252. \href{https://doi.org/10.1007/BF01877709}{doi:10.1007/BF01877709}.

\bibitem{dittner2} P. Dittner, Invariant tensors in $\mathrm{SU}(3)$. II, \emph{Commun. Math. Phys.} \textbf{27} (1972), 44--52. \href{https://doi.org/10.1007/BF01649658}{doi:10.1007/BF01649658}.

\bibitem{dk} J.-G. Dumas and E. Kaltofen, Essentially optimal interactive certificates in linear algebra, in \emph{Proceedings of ISSAC 2014}, ACM, 2014, 146--153. \ar{1401.4567}.

\bibitem{eis} D. Eisenbud, \emph{Commutative Algebra with a View Toward Algebraic Geometry}, Graduate Texts in Mathematics 150, Springer, 1995.

\bibitem{er} P. Etingof and E. Rains, On Cohen--Macaulayness of algebras generated by generalized power \mbox{sums}, with an appendix by M. Feigin, \emph{Comm. Math. Phys.} \textbf{347} (2016), 163--182. \href{https://doi.org/10.1007/s00220-016-2657-0}{doi:10.1007/s00220-016-2657-0}. \ar{1507.07485}.

\bibitem{fh} W. Fulton and J. Harris, \emph{Representation Theory. A First Course}, Graduate Texts in Mathematics 129, Springer, 1991.

\bibitem{tensor} C. Garoni, Tensor product of GLT sequences, preprint (2026), \ar{2603.00083}.

\bibitem{glt} C. Garoni and S. Serra-Capizzano, \emph{Generalized Locally Toeplitz Sequences. Theory and Applications}, Vol.~I, Springer, 2017.

\bibitem{graham} P. Graham, Freeness and first relations for deformed Newton sums, unreviewed preprint, \href{https://hexagonmath.org/2612.00204v3}{hexagon:2612.00204v3} (2026).

\bibitem{hw} A. J. Hoffman and H. W. Wielandt, The variation of the spectrum of a normal matrix, \emph{Duke Math. J.} \textbf{20} (1953), 37--39. \href{https://doi.org/10.1215/S0012-7094-53-02004-3}{doi:10.1215/S0012-7094-53-02004-3}.

\bibitem{huang} W. Huang, X. Wang and Z. Zeng, Asymptotic behavior of singular values of Toeplitz and Hankel operators on Fock-type spaces, \emph{Banach J. Math. Anal.} \textbf{20} (2026), Article~16. \href{https://doi.org/10.1007/s43037-025-00477-8}{doi:10.1007/s43037-025-00477-8}.

\bibitem{lefloch} Y. Le Floch, Bounds for fidelity of semiclassical Lagrangian states in K\"ahler quantization, \emph{J. Math. Phys.} \textbf{59} (2018), no.~8, 082103. \href{https://doi.org/10.1063/1.5030410}{doi:10.1063/1.5030410}. \ar{1705.01374}.

\bibitem{mirsky} L. Mirsky, Symmetric gauge functions and unitarily invariant norms, \emph{Quart. J. Math.} \textbf{11} (1960), 50--59. \href{https://doi.org/10.1093/qmath/11.1.50}{doi:10.1093/qmath/11.1.50}.

\bibitem{uribe} S. P\'erez-Esteva and A. Uribe, Szeg\H o limit theorems for singular Berezin--Toeplitz operators, \emph{J. Funct. Anal.} \textbf{278} (2020), 108301. \href{https://doi.org/10.1016/j.jfa.2019.108301}{doi:10.1016/j.jfa.2019.108301}. \ar{1801.00366}.

\bibitem{procesi} C. Procesi, The invariant theory of $n\times n$ matrices, \emph{Adv. Math.} \textbf{19} (1976), 306--381. \href{https://doi.org/10.1016/0001-8708(76)90027-X}{doi:10.1016/0001-8708(76)90027-X}.

\bibitem{ramirez} D. I. Ramirez-Monta\~no, A Szeg\H o limit theorem for a class of Toeplitz operators on the Bergman space of the unit ball with singular symbols, \emph{J. Spectr. Theory} \textbf{16} (2026), no.~4, 1429--1471. \href{https://doi.org/10.4171/JST/619}{doi:10.4171/JST/619}.

\bibitem{tilli} P. Tilli, Locally Toeplitz sequences: spectral properties and applications, \emph{Linear Algebra Appl.} \textbf{278} (1998), 91--120. \href{https://doi.org/10.1016/S0024-3795(97)10079-9}{doi:10.1016/S0024-3795(97)10079-9}.

\bibitem{vaccarino} F. Vaccarino, The ring of multisymmetric functions, \emph{Ann. Inst. Fourier} \textbf{55} (2005), no.~3, 717--731. \href{https://doi.org/10.5802/aif.2111}{doi:10.5802/aif.2111}.
\end{thebibliography}
\end{document}